\documentclass[11pt,a4paper]{article}
\usepackage[margin=28.5mm,top=26mm,bottom=25mm,headheight=23pt,headsep=7mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,microtype,tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{ink}{HTML}{15334D}
\definecolor{teal}{HTML}{006779}
\definecolor{rust}{HTML}{A14323}
\definecolor{rulegray}{HTML}{AEC5CD}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Saman Farhat},
 pdftitle={When does a root polytope attain the broken-circuit bound?},
 pdfdisplaydoctitle=true,bookmarksnumbered=true]{hyperref}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height .45pt\hfill}}
\newtheoremstyle{result}{7pt}{7pt}{\itshape}{}{\color{ink}\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{main}{Theorem}

\newtheorem{lem}{Lemma}
\newtheorem{prop}[lem]{Proposition}
\newtheorem{cor}[lem]{Corollary}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\head}[1]{\par\smallskip\noindent\textbf{\color{teal}#1.}\enspace}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\cone}{\operatorname{cone}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\lk}{\operatorname{lk}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\br}[1]{[#1]_t}
\newcommand{\lists}{\mathcal L}
\newcommand{\ce}{\preceq}
\newcommand{\TT}{\mathcal T}
\newcommand{\RRR}{\mathcal R}
\tikzset{ar/.style={-{Stealth[length=2mm]},draw=ink,line width=.9pt},
 dot/.style={circle,draw=ink,fill=white,inner sep=1.6pt,minimum size=5.8mm},
 hi/.style={ar,draw=rust,line width=1.1pt}}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{When does a root polytope attain the broken-circuit bound?}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={When does a root polytope attain the broken-circuit bound?},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{When does a root polytope attain the broken-circuit bound?}{Saman Farhat}

\begin{abstract}\noindent
For a simple regular matroid $M$, the normalized volume of the
extended root polytope of an acyclic signing is at most $T_M(1,0)$ for the
Tutte polynomial $T_M$. Here the signing gives signs to the columns of a
totally unimodular representation so that some linear functional is
positive on all of them, and the polytope is the convex hull of zero and
the signed columns. Its normalized volume is the value at one of its
Ehrhart numerator, the $h^*$-polynomial. We prove that some signing attains the bound if and only
if the broken-circuit polynomial $t^dT_M(t^{-1},0)$ is palindromic. In that
case exactly $\prod_i(2|E_i|)$ signings attain it, where the $E_i$ are the
components of $M$.

The proof gives two coefficientwise bounds on the Ehrhart numerator. Both
follow from a comparison of triangulations of real point configurations
with broken-circuit complexes. The comparison allows unused points, and
circuit Radon points determine equality: both bounds are attained exactly
when, for every circuit, the columns on each side of the dependence have
the same sum and that sum is again a column.

For orientations of a connected simple graph, a single orientation can
fail to maximize all coefficients of the numerator at once. The smallest
such order is seven for acyclic orientations and five for arbitrary
orientations; the smaller orders are checked by enumeration. We determine
the maximal polynomials on $K_{2,m}$ in both classes and, in the acyclic
case, for a planar family built from two squares.
\end{abstract}

\sect{Introduction}\label{se:intro}
For an arc $u\to v$ of a connected simple graph put
$a_{uv}=\mathbf e_v-\mathbf e_u$. The \emph{extended root polytope} of an
orientation $D$ is $P_D=\conv(0,a_{uv}:u\to v)$. For a lattice polytope $P$
of dimension $d$, the numerator $I_P$ of the Ehrhart series, defined by
$\sum_{k\ge0}|kP\cap\ZZ^d|t^k=I_P(t)/(1-t)^{d+1}$, is a polynomial of degree
at most $d$ with nonnegative coefficients, and $I_P(1)$ is $d!$ times the
volume \cite[Theorem 2.1]{St}. Write $I_D$ for this numerator. We ask how
large $I_D(1)$ can be when $D$ ranges over the acyclic orientations of a
fixed graph, and which polynomials $I_D$ occur.

The cycle matroid of the graph gives the broken-circuit bound of the
title. Let $M$ be this matroid, of rank $d$, and let $T_M$ be its Tutte
polynomial. Put
\[
                              H_M(t)=t^dT_M(t^{-1},0).
\]
Write $f\ce g$ when $g-f$ has nonnegative coefficients. We prove in
Theorem~\ref{th:coeff} that $I_D\ce H_M$ for every acyclic orientation. On
$K_4$ all acyclic orientations give $I_D(t)=1+3t+t^2$, while
$H_M(t)=1+3t+2t^2$. The values at one are five and six, and five is the
normalized volume of the root polytope. So no orientation of $K_4$ attains
the bound $T_M(1,0)$, and no orientation is better than any other.

Two questions follow. For which graphs does some acyclic orientation
attain the bound, and by how many? When none does, is there at least one
orientation maximizing every coefficient of $I_D$ at once? We call a polynomial \emph{greatest} if it dominates every other
one coefficientwise and \emph{maximal} if no different polynomial dominates
it. The two questions are independent. The acyclic orientations of $K_{2,3}$
have a greatest polynomial although none attains the bound, and those of a
planar graph on seven vertices have none.

For the first question we pass to regular matroids. Let $B=(b_e:e\in E)$
be a totally unimodular matrix of full row rank $d\ge1$ with no zero or
proportional columns. It represents a simple regular matroid $M$. A signing
$\sigma\in\{1,-1\}^E$ gives columns $a_e=\sigma_e b_e$. It is \emph{acyclic}
if some linear functional is strictly positive on all $a_e$. Consider the
extended root polytope
\[
                            P_\sigma=\conv(0,a_e:e\in E),
\]
and define $H_M(t)=t^dT_M(t^{-1},0)$ as above; we call it the
broken-circuit polynomial. For a connected graph, deleting one coordinate
of the incidence matrix gives such a matrix. Its signings are the
orientations and its acyclic signings are the acyclic orientations. A
palindromic polynomial has symmetric coefficients from the constant term to
the last nonzero term. We write $\operatorname{Vol}$ for $d!$ times
Euclidean volume in the standard lattice. A circuit of $M$ is a minimal
dependent set. The components of $M$ are the classes of the relation on $E$
generated by belonging to a common circuit. A coloop is an element lying in
no circuit, and it is a component by itself. Call an acyclic signing
\emph{extremal} if it attains the bound $T_M(1,0)$.

\begin{main}[Attainment and count]\label{th:count}
Every acyclic signing satisfies $\operatorname{Vol}(P_\sigma)\le T_M(1,0)$.
Let $E_1,\ldots,E_s$ be the components of $M$, counting each coloop
separately. The number of acyclic signings attaining the bound is
\[
 \begin{cases}
  \displaystyle\prod_{i=1}^s(2|E_i|),& H_M(t)\text{ is palindromic},\\
  0,&\text{otherwise}.
 \end{cases}
\]
The count is on the given labels and includes both global signs.
\end{main}

So attainment depends on $M$ alone, and the extremal signings are few. In
each of them every component has one column that is greatest under every
positive functional. Its label and sign determine all directions in that
component, which leaves $2|E_i|$ choices for a component. For graphs the
answer is combinatorial. A graph with at least one edge has an extremal
acyclic orientation if and only if it is a ring graph
\cite[Definition 2.6]{GRV}. This means that every block other than a bridge
or an isolated vertex arises from a cycle by repeatedly adding a path of
length at least two between adjacent vertices. If the blocks with edges have
$m_1,\ldots,m_s$ edges, the number of extremal orientations is
$\prod_i(2m_i)$ (Corollary~\ref{co:graph}). Since $K_4$ is 3-connected and
not a cycle, it is not a ring graph, and the deficit of one in the example
is unavoidable.

\subsection{Two coefficient bounds}
Let $C$ denote the cone of the signed columns. Write $\mathcal D$
for the sets $J\subseteq E$ whose columns are not all in any proper
face of $C$. Equivalently, $J$ meets every nonempty support of a
functional nonnegative on the columns. For a graph these sets are
the dijoins, the sets of arcs meeting every directed cut. Put $r(J)=\dim\spn(a_e:e\in J)$ and define
\begin{equation}\label{eq:S}
 S_\sigma(t)=\sum_{J\in\mathcal D}(-1)^{|J|-r(J)}(t-1)^{d-r(J)},
 \qquad
 I_\sigma(t)=(1-t)^{d+1}\sum_{k\ge0}|kP_\sigma\cap\ZZ^d|t^k .
\end{equation}
Thus $I_\sigma$ is the Ehrhart $h^*$-polynomial, also called the
interior polynomial in this setting. For a circuit $Z$, the support of a
minimal dependence, total unimodularity gives a partition
$Z=Z^+\sqcup Z^-$ with
\[
 w_Z=\sum_{e\in Z^+}a_e=\sum_{e\in Z^-}a_e .
\]
Indeed, extend all but one circuit column to a basis and use
Cramer's rule. Acyclicity makes both parts nonempty.

\begin{main}[Coefficient bounds]\label{th:coeff}
For every acyclic signing,
\[
                 I_\sigma(t)\ce H_M(t),\qquad
                 I_\sigma(t)\ce S_\sigma(t).
\]
Equality in either comparison, equality in both and attainment of the
volume bound are equivalent. They hold precisely when $w_Z$ is
a column of the signed matrix for every circuit $Z$. The column
need not belong to $Z$.
\end{main}

We call the condition on the circuits the \emph{circuit test}. On $K_4$
with arcs $i\to j$ for $i<j$ it fails for one circuit only, the cycle
$1\to3\leftarrow2\to4\leftarrow1$. Here $a_{13}+a_{24}=a_{14}+a_{23}$ has
four nonzero coordinates and is no arc vector. Moreover
$S_\sigma(t)=1+4t+t^2$, so $I_\sigma$ is below $H_M$ in degree two and
below $S_\sigma$ in degree one. The two bounds are incomparable. Orient a
4-cycle alternately. Then $I_\sigma=1+t$, $H_M=1+t+t^2$ and
$S_\sigma=1+2t$, so each bound exceeds the other in one coefficient.

\head{The comparison behind both bounds}
Both inequalities in Theorem~\ref{th:coeff} come from one theorem about
point configurations, Theorem~\ref{ma:fan}. Take a finite list of vectors
$b_e$ spanning a space of dimension $d$ and positive on a linear functional
$\ell$, and cut the cone $C=\cone(b_e:e\in E)$ by $\ell=1$. The result is
a point configuration $A$ in an affine hyperplane. Two simplicial complexes
live on $A$. One is a triangulation of $\conv(A)$ coming from a simplicial
fan supported on $C$; it need not use every point. The other is the complex
$\Delta$ of sets containing no broken circuit, where a broken circuit is a
circuit with its least element deleted and the order of the labels is fixed.
Theorem~\ref{ma:fan} compares the two complexes through the polynomials
$\sum_{J\in K}(t-1)^{d-|J|}$, the ordinary $h$-polynomials read backwards:
that of the triangulation is bounded by that of $\Delta$. The same holds
when the faces lying on the boundary of $C$ are removed from both. Equality
holds exactly when the triangulation uses all of $A$ and contains the Radon
point of each circuit. This is the point where the convex hulls of the two
sides of the dependence meet. To compare coefficients,
Sections~\ref{se:cone} and~\ref{se:equality} realize each one as the
dimension of a kernel and embed the kernels of the fan into those of
$\Delta$.

Now let the list be the signed columns $a_e$. Triangulate the facets of
$P_\sigma$ that avoid zero and cone their simplices to zero. This gives such
a fan on $C=\cone(a_e:e\in E)$, and every full cone is unimodular. Counting lattice points simplex by
simplex identifies $I_\sigma$ with the polynomial of the fan, and the two
polynomials of $\Delta$ are $H_M$ and $S_\sigma$ (Section~\ref{se:root}).
So Theorem~\ref{ma:fan} gives Theorem~\ref{th:coeff}. A Radon point lies in
$A$ exactly when its ray is generated by a column, and the ray is that of
$w_Z$. This is the circuit test. For an extremal signing the section of the
fan is itself a broken-circuit complex, and the common polynomial of
Theorem~\ref{th:coeff} factors as $\prod_Z(1+t+\cdots+t^{|Z|-2})$ over the
circuits of a decomposition of $M$ (Corollary~\ref{co:triang}).

\subsection{Greatest and maximal polynomials}
The second question concerns the orientations of one fixed graph, acyclic
or not. For an orientation $D$ the polynomial $I_D$ is given by \eqref{eq:S}
for the arc matrix of $D$ with one row deleted. Among acyclic orientations
of $K_{2,m}$, $m\ge3$, the greatest polynomial is
$(1+t)^{m-2}(1+t+t^2)$, attained $4m$ times. None attains the bound: the
largest volume $3\cdot2^{m-2}$ falls short of $2^m-1$. Among all
orientations there is no greatest polynomial. The only maximal ones are
$(1+t)^{m-2}(1+t+2t^2)$ and $(1+t)^{m-1}(1+t^2)$. Both have volume $2^m$,
and they are attained $2m(2^{m-1}-2)$ and $2^m-2$ times
(Theorem~\ref{th:poles}).

Theorem~\ref{th:threshold} finds where a greatest polynomial first fails.
Among connected simple graphs, every graph with fewer than seven vertices
has a greatest acyclic polynomial, and every order from seven on admits a
planar 2-connected graph without one. If directed cycles are allowed the
threshold is five, and $K_{2,3}$ is the only five-vertex example. In the
planar examples the coefficients of $t^2$ and of $t^{n-2}$ cannot be
maximized together, and reversing one edge passes from one maximum to the
other. The claims about the smaller orders rest on a finite search, which
Section~\ref{se:greatest} describes.

The planar examples form a family $G_k$: two squares meeting at one vertex,
with the two opposite vertices joined by a path of length $k$. The graph
$G_k$ has $k+6$ vertices. For every $k\ge1$
the acyclic orientations of $G_k$ have exactly two maximal polynomials,
$P_k$ and $Q_k$ (Theorem~\ref{th:two}). The larger volume belongs to $Q_1$,
to both at $k=2$ and to $P_k$ for $k\ge3$. Identifying one vertex of each
of $b$ copies of $G_2$ gives a graph whose acyclic orientations have
exactly $b+1$ maximal polynomials, all of the same volume
(Corollary~\ref{co:many}). So the number of maximal polynomials is
unbounded.

\head{Earlier results and scope}
K\'alm\'an and T\'othm\'er\'esz \cite[Theorems 1.7 and 1.8]{KT}
give the degree and leading coefficient of $I_\sigma$ for oriented
regular matroids. The latter counts distinct column sums over minimum
dijoins. For connected acyclic digraphs the companion paper
\cite[\S\S7.1--7.2]{SAF} compares this count with the number of
minimum dijoins. Its one-spin polynomial satisfies $F(1-t)=S_\sigma(t)$.
For disconnected graphs take the product over components. We share the
broken-circuit cancellation and boundary method for this case.
The proofs here require no spin results.

Le \cite[Theorem 1.2]{Le} characterized the matroids with palindromic
$H_M$: each component is a coloop or an iterated parallel connection of
circuits of size at least three. We identify these as exactly the matroids
admitting equality and recover all the signs from a choice of one signed
element per component. Section~\ref{se:gap} explains how the count then
follows also from the bounded-region theorem of Greene and
Zaslavsky~\cite{GZ}.

K\'alm\'an and T\'othm\'er\'esz compare graph minors in \cite{KTm}.
For orientations of a fixed graph, \cite[\S3, Example 3.4]{KT}
already shows that $K_{2,4}$ has no simultaneous maximum when
directed cycles are allowed. We prove sharp thresholds for the two
classes. Contracting the joining path in $G_k$ recovers their graph.
Sections~\ref{se:paths} and~\ref{se:both} give exact formulas.

\head{Proof outline}
Theorem~\ref{ma:fan} compares two pairs of complexes on a real
configuration. In Sections~\ref{se:cone} and~\ref{se:equality}
we embed one family of kernels into another and detect equality
by intersections of cones. Section~\ref{se:root} uses unimodularity
to pass to lattice points. Section~\ref{se:class} constructs the
extremal signings. The graph examples start in Section~\ref{se:examples},
and Sections~\ref{se:greatest}, \ref{se:paths} and~\ref{se:both} prove
Theorems~\ref{th:threshold}, \ref{th:poles} and~\ref{th:two}.
For connected $M$ of rank at least two, Section~\ref{se:gap} bounds the
deficit $T_M(1,0)-\operatorname{Vol}(P_\sigma)$ below by $\beta(M)-1$,
where $\beta(M)$ is the coefficient of $x$ in $T_M(x,0)$. Equality occurs
on $K_4$. Appendix~\ref{app:table} derives the polynomials $P_k$ and $Q_k$.

\sect{A comparison for triangulations}\label{se:cone}
Throughout Sections~\ref{se:cone} and~\ref{se:equality} let $(b_e:e\in E)$ be
any finite list of vectors spanning a real space $V$ of dimension $d\ge1$.
Assume $\ell(b_e)>0$ for every $e$, for a linear functional $\ell$ on $V$,
and set $C=\cone(b_e:e\in E)$. In particular no $b_e$ is zero. The section
$\ell=1$ gives the point set
$A=\{b_e/\ell(b_e):e\in E\}$, merging coincident points.

A subset $J\subseteq E$ is \emph{independent} if the vectors $b_e$ with
$e\in J$ are linearly independent. A \emph{circuit} is a minimal dependent
subset of $E$ and a \emph{basis} a maximal independent subset. Recall that a
\emph{fan} is a finite collection of cones closed under taking faces, in
which any two cones meet in a common face. It is \emph{simplicial} if each
cone is spanned by linearly independent rays, and \emph{supported on} $C$ if
the union of its cones is $C$. Take a simplicial fan $\TT$ supported on $C$
whose rays use one label each from the list: each ray is generated by one of
the vectors $b_e$, with one label chosen for each ray. Intersecting with
$\ell=1$ turns $\TT$ into a triangulation of the polytope $\conv(A)$ with
vertices in $A$. We do not require a regular triangulation, meaning one
induced by lifting the points, or use of every point.

Fix a total order on $E$. A \emph{broken circuit} is a circuit with its
least element deleted. Let $\Delta$ be the complex of subsets that contain
no broken circuit, called NBC sets. They are independent, since a dependent
set contains a circuit and with it a broken circuit. For $K=\TT$ or
$\Delta$, write $K_\partial$ for the faces contained in a proper face of
$C$: for a face of $\TT$ this is the cone itself, and for an NBC set it
means all of its vectors. Write $\varnothing_{\rm v}$ for the void complex
with no faces, distinct from $\{\emptyset\}$. Define
\begin{equation}\label{e:rel}
 H(K,L;t)=\sum_{J\in K\setminus L}(t-1)^{d-|J|},
 \qquad
 \RRR_i(K,L)=[t^i]H(K,L;t),
\end{equation}
where $[t^i]$ extracts the coefficient of $t^i$. This convention reverses
the ordinary $h$-vector when $L$ is void. Namely, the ordinary
$h$-polynomial of a complex $K$ of dimension $D$ is
$h_K(t)=\sum_{J\in K}t^{|J|}(1-t)^{D+1-|J|}$, and its coefficients form the
$h$-vector. Here $D=d-1$ and
$h_K(t)=t^dH(K,\varnothing_{\rm v};t^{-1})$.

The points of $A$ lie in the affine hyperplane $\ell=1$. A circuit $Z$ of
the list is also a minimal affine dependence among these points: applying
$\ell$ to a relation $\sum_{e\in Z}c_eb_e=0$ shows that the coefficients
$c_e\ell(b_e)$ sum to zero, and dividing by $\ell(b_e)>0$ keeps their signs.
We therefore call it an affine circuit of $A$. Its sign classes $Z^+$ and
$Z^-$ are the sets on which $c_e$ is positive and negative. The convex hulls
of the two classes meet, by Radon's theorem, and in a single point, because
the dependence is unique up to scale. We call this point the \emph{Radon
point} of the circuit.

\begin{main}[Fan comparison and equality]\label{ma:fan}
For every such fan and every order of the labels,
\begin{align*}
 H(\TT,\varnothing_{\rm v};t)&\ce H(\Delta,\varnothing_{\rm v};t),\\
 H(\TT,\TT_\partial;t)&\ce H(\Delta,\Delta_\partial;t).
\end{align*}
The following are equivalent.
\begin{enumerate}
\item The first bound is an equality.
\item The second bound is an equality.
\item There are as many maximal cones as NBC bases.
\item The section uses all points of $A$, and the Radon point of each circuit of $A$ belongs to $A$.
\item The section uses all points of $A$ and is the unique triangulation with vertex set $A$.
\end{enumerate}
\end{main}
\noindent
Setting $t=1$ in $H(K,L;t)$ leaves only the terms with $|J|=d$. So it counts
the $d$-element faces of $K$ outside $L$. These are the maximal cones of
$\TT$ and the NBC bases, and none of them lies in a proper face of $C$.
Thus the inequalities imply the equivalence of the first three conditions:
both say at $t=1$ that the number of maximal cones is at least the number of
NBC bases, and a polynomial with nonnegative coefficients that vanishes at
one is zero. A coefficient needs more information. We realize each
coefficient as the dimension of a kernel and embed the fan kernel into the
NBC kernel. This compares a triangulation and a broken-circuit complex on
one configuration. The weak-map inequalities of Liu and Mason~\cite{LM}
compare complexes associated with two matroids.

\subsection{The boundary of the broken-circuit complex}
We call $\Delta_\partial$ the boundary here solely in the sense of
containment in a proper face of $C$. It need not be a sphere. A complex is
\emph{pure} if all its maximal faces have the same dimension, and the
\emph{link} of a face $F$ of a complex $K$ is the complex
$\lk_KF=\{J\setminus F:F\subseteq J\in K\}$ of faces containing $F$. We use
the homological criterion for Cohen--Macaulayness over $\RR$. In a pure
complex the reduced homology of each link, including the link of the empty
face, must vanish below its dimension.

\begin{lem}\label{l:cm}
$\Delta$ is Cohen--Macaulay of dimension $d-1$, and $\Delta_\partial$ is
Cohen--Macaulay of dimension $d-2$, over $\RR$.
\end{lem}
\begin{proof}
We first record two facts about bases, reading sets as increasing lists.
A \emph{shelling} of a pure complex is an order of its facets in which, for
every facet $B$ and every earlier facet $A$, some earlier facet $B'$ meets
$B$ in a ridge, meaning a face of codimension one, that contains $A\cap B$.
The \emph{fundamental circuit} of a label $z$ with respect to a basis $B$
not containing it is the unique circuit contained in $B\cup\{z\}$.

Every face $F$ of $\Delta$ extends to its lexicographically first containing
basis, and that basis is NBC. Indeed if this basis contained a broken
circuit $Z\setminus\{z\}$, with $z$ the least element of a circuit $Z$, then
$z$ would not belong to the basis. Some member $g$ of $Z\setminus\{z\}$
would lie outside the face, since $F$ is NBC. The circuit $Z$ is the
fundamental circuit of $z$ with respect to the basis, so $g$ could be
replaced by the smaller omitted element $z$. This gives a basis containing
$F$ that is lexicographically smaller, because $z<g$ and the labels below
$z$ are unchanged.

The NBC bases in lexicographic order shell $\Delta$. For earlier $A$ and
later $B$, add the first element of $A\triangle B$ to $B$. This element
belongs to $A$, every label below it belongs to both bases or to neither,
and it is smaller than every element of $B\setminus A$. Its fundamental
circuit contains some $f\in B\setminus A$, since otherwise it would be a
circuit inside $A$. The first basis extending $B-f$ is NBC and earlier than
$B$, because $B-f$ together with the added element is such a basis. Its
intersection with $B$ is a ridge, namely $B-f$, and it contains $A\cap B$
because $f\notin A$. This is the shelling criterion. This also proves the
assertion on every restriction to a flat, with the induced order. A flat is
a set of labels such that a circuit with all but one element in the set lies
in the set, so the circuits inside a flat are the circuits of the
restriction. Since $\Delta$ is shellable, it is Cohen--Macaulay of dimension
$d-1$.

We assemble $\Delta_\partial$ from these restrictions. Over each proper
face $P$ of the section, the generators present form a flat of rank
$\dim P+1$, by the supporting functional. There is a nonzero functional
that is nonnegative on $C$ and zero on $C$ exactly along the cone over $P$;
the generators on which it vanishes are the generators present, and they
form a flat because the functional annihilates every vector in their span.
An NBC set lies in a proper face of $C$ precisely when its points lie in
some proper face of the section. The corresponding restricted complexes
have dimension $\dim P$ and intersect in the piece over the common face. The
empty face gives $\{\emptyset\}$.

Use a line shelling of the boundary of the section~\cite{BM}.
For the gluing step, let $X_Q$ denote the restriction over a face $Q$,
including $X_\varnothing=\{\emptyset\}$. It suffices to consider a pure
shellable polytopal subcomplex of dimension $m$ with facets
$Q_1,\ldots,Q_s$. The restrictions on faces satisfy
$X_Q\cap X_{Q'}=X_{Q\cap Q'}$, and $X_Q$ is Cohen--Macaulay of dimension
$\dim Q$. We prove by induction on $m$ that the union of the restrictions
over the facets is Cohen--Macaulay of dimension $m$.

In dimension $-1$ the union is $\{\emptyset\}$. At a subsequent shelling
step $j>1$, the intersection of $Q_j$ with the preceding facets is the
union of an initial segment of a shelling of $\partial Q_j$. It is pure
of dimension $m-1$ and shellable. By the intersection identity, the
intersection of $X_{Q_j}$ with the preceding union is exactly the
union of the restrictions over this attaching subcomplex. By the
dimension induction it is Cohen--Macaulay of dimension $m-1$. This
includes $m=0$, where the attaching subcomplex has only the empty face.

The first piece and every subsequent union are pure of dimension $m$,
since each added piece is pure of that dimension. For a face $F$ in both
parts, the two links have dimension $m-|F|$ and their intersection is the
link in the attaching complex, of dimension $m-1-|F|$. The reduced
Mayer--Vietoris sequence gives vanishing below $m-|F|$ for the union link:
in degree $i<m-|F|$ the homology of the two links in degree $i$ and that
of the intersection in degree $i-1$ both vanish. For a face belonging
to just one part the link is unchanged. This proves the assertion,
including the link of the empty face.
The boundary has dimension $d-2$, so this gives the claimed
dimension and Cohen--Macaulayness of $\Delta_\partial$.
\end{proof}

\subsection{Coefficients as kernel dimensions}\label{se:stress}
We describe the relative stress calculation explicitly. It is a form of the
combinatorial Ishida complex \cite{Ad,Lee,TW}. Let $V^*$ be the dual space
of $V$. Suppose $K$ is Cohen--Macaulay of dimension $d-1$ and $L$ is void or
a Cohen--Macaulay subcomplex of dimension $d-2$. All faces of $K$ are
independent. For a face $J$ put
$U_J=\{\phi\in V^*: \phi(b_e)=0\text{ for } e\in J\}$, the annihilator of
the vectors of $J$; it has dimension $d-|J|$. For fixed $0\le i\le d$ use
the chain groups
\[
 C_j^i(K,L)=\bigoplus_{J\in K\setminus L,\ |J|=j}\!
                      \bigwedge^i U_J .
\]
Thus a chain attaches to each $j$-face an alternating $i$-form vanishing on
the span of that face. The boundary deletes one vertex with the ordinary
alternating sign and includes the coefficient space into the larger
annihilator. Terms in $L$ vanish, in the sense that such a face contributes
no summand. The empty face, when present, has degree zero. The use of
cardinality in place of dimension shifts the usual augmented simplicial
degrees by one.

\begin{lem}\label{l:kernel}
$\RRR_i(K,L)=\dim\ker(\partial:C_{d-i}^i\to C_{d-i-1}^i)$,
where groups in negative degrees are zero.
\end{lem}
\begin{proof}
Since $\dim U_J=d-|J|$, there are no terms above $d-i$: the exterior power
$\bigwedge^iU_J$ vanishes for $|J|>d-i$. So the kernel in the statement is
the homology of $C^i$ in degree $d-i$. We prove exactness below $d-i$.

For every $J$, evaluation $V^*\to\RR^J$ is onto, with kernel $U_J$.
Resolve $\bigwedge^i U_J$ by the exact sequence
\[
 0\longrightarrow\bigwedge^i U_J\longrightarrow D_0(J)
  \longrightarrow D_1(J)\longrightarrow\cdots
  \longrightarrow D_i(J)\longrightarrow0,
\quad
 D_a(J)=\bigwedge^{i-a}V^*\otimes\Sym^a(\RR^J).
\]
The maps remove one exterior factor with alternating sign and multiply by
its evaluation in the symmetric factor. Splitting the surjection gives the
homogeneous pieces of the ordinary Koszul complex on the coordinates of
$\RR^J$, proving exactness. On deleting a vertex, project away its
coordinate. These maps commute with the resolution maps, yielding an exact
sequence of chain complexes
\[
 0\longrightarrow C^i\longrightarrow D^0\longrightarrow\cdots
 \longrightarrow D^i\longrightarrow0,
\]
where $D^a$ has the summand $D_a(J)$ in degree $|J|$ for each
$J\in K\setminus L$.

For fixed $a$, the complex of the $D_a(J)$ splits by monomials in the
symmetric factor. A monomial supported on $A$ keeps exactly the faces
containing $A$, since projecting away a coordinate kills precisely the
monomials that use it. Up to a constant exterior factor and the usual
orientation signs this is the augmented chain complex of $(\lk_K A,\lk_L A)$
with a face of link dimension $b$ in degree $b+1+|A|$. If $A\notin L$ use
the void second link. The two link dimensions are $d-1-|A|$ and, for
$A\in L$, $d-2-|A|$. The reduced homology of a Cohen--Macaulay complex
vanishes below its dimension. The relative long exact sequence \cite{AS}
then leaves homology only in the top degree of the pair, which is chain
degree $d$. So $D^a$ has no homology below chain degree $d$.

Break the resolution into short exact sequences, beginning at $D_i$. In
$0\to A\to B\to C\to0$, vanishing of $H_j(B)$ and $H_{j+1}(C)$ forces
$H_j(A)=0$. Thus each step to the left costs at most one degree, and $C^i$
has no homology below $d-i$. Its homology in degree $d-i$ therefore has a
dimension equal to the Euler sum at that degree,
\[
 \sum_{J\in K\setminus L}(-1)^{d-i-|J|}\binom{d-|J|}{i},
\]
with zero terms omitted. This is precisely \eqref{e:rel}.
\end{proof}

\subsection{Embedding the kernels}
The section of $\TT$ is a triangulated ball with boundary $\TT_\partial$.
Its links are balls or spheres, so they satisfy the criterion stated before
Lemma~\ref{l:cm}. Hence Lemma~\ref{l:kernel} applies to the pairs
$(\TT,\varnothing_{\rm v})$ and $(\TT,\TT_\partial)$, and by
Lemma~\ref{l:cm} also to $(\Delta,\varnothing_{\rm v})$ and
$(\Delta,\Delta_\partial)$. To compare the kernels we construct an injective
chain map from the fan complex to the NBC complex. A face of the fan may
contain a broken circuit. We therefore send it to a linear combination of
NBC faces.

\head{The Orlik--Solomon boundary}
In the exterior algebra on symbols $x_e$ use the derivation $\partial$ with
$\partial x_e=1$; thus
$\partial(x_{e_1}\wedge\cdots\wedge x_{e_j})=\sum_p(-1)^{p-1}x_{e_1}\wedge
\cdots\widehat{x_{e_p}}\cdots\wedge x_{e_j}$. Take the quotient by the ideal
generated by $\partial x_B$ for each circuit $B$. Here $x_B$ is the ordered
wedge product. This is the Orlik--Solomon algebra~\cite{OS}. For the
independence of a signed sum from the triangulation see Eur and Lam
\cite[Theorem 2.11]{EL}. We need independence of the individual face
classes of a fixed fan in each span.

Three consequences of the definition will be used. The boundary descends to
the quotient since $\partial^2=0$. Dependent monomials vanish, as is seen
by multiplying a circuit relation by one of its members. Finally,
straightening a broken circuit replaces a set by earlier sets in
lexicographic order, all with the same linear span. Namely, if an independent set $F$
contains $B\setminus\{b\}$ for a circuit $B$ with least element $b$, the relation $\partial x_B=0$
expresses $x_{B\setminus b}$ in terms of the $x_{B\setminus b'}$ with
$b'\in B\setminus\{b\}$, and wedging with $x_{F\setminus B}$ replaces $F$ by
the sets $(B\setminus b')\cup(F\setminus B)$. In particular the NBC
monomials span.

For clarity, the standard NBC independence argument uses flags. Given an
NBC face $e_1<\cdots<e_j$, let $V_i$ be the span of the generators from
$e_i$ through $e_j$, and $V_{j+1}=0$. The generators $e_i,\ldots,e_j$ are
independent, so $\dim V_i=j+1-i$ and every layer $V_i\setminus V_{i+1}$
contains $e_i$. Send each symbol whose vector lies in $V_i\setminus V_{i+1}$
to the $i$th basis vector of $\RR^j$, and all others to zero. Extend this to
a map of exterior algebras. We claim that it kills each circuit boundary, so
that it descends to the Orlik--Solomon algebra.

A circuit not contained in $V_1$ has at least two members outside, since
with a single member outside that member would lie in the span of the
others. Every term of the boundary still contains such a member and maps to
zero. A circuit contained in $V_1$ has two members in the same layer, since
a choice of one per occupied layer is independent: the vector from the
lowest chosen layer lies in no span of the others. For this latter circuit
the map commutes with the boundary on its symbols and kills their wedge,
because two of the images coincide.

The image of a monomial $x_F$ with $|F|=j$ is nonzero only if $F$ is a basis
of $V_1$ using one vector per layer. Now let $F$ be an NBC set with that
property. It must contain $e_1$, the least element of the flat spanned by
$V_1$. Indeed $e_1$ is least in its flat, since a smaller vector there would
give a broken circuit in the chosen face. Any NBC basis omitting the least
element of its flat likewise contains a broken circuit: the fundamental
circuit of that element is one. Now continue inside $V_2$ and down the
flag. It follows that $F=\{e_1,\ldots,e_j\}$. Applying the map to a linear
relation among NBC monomials of degree $j$ therefore picks out the
coefficient of the chosen face. This proves independence and gives the NBC
basis in every degree.

\head{A three-vector example}
Take $b_1,b_2$ independent and $b_3=b_1+b_2$, ordered by index. The ray
$b_3$ cuts the cone into the cones on $\{1,3\}$ and $\{2,3\}$. The second
is a broken circuit. The relation $\partial(x_1\wedge x_2\wedge x_3)=0$ gives
\[
              x_2\wedge x_3=x_1\wedge x_3-x_1\wedge x_2 .
\]
The two fan classes become independent combinations of the two NBC classes.
This is the basic change of basis used in the comparison.

\head{Independence of fan faces}
Fix $j$ and orient each $j$-dimensional span separately, meaning each
$j$-dimensional subspace of $V$ spanned by generators. On independent
ordered $j$-sets take the map
\begin{equation}\label{e:ind}
 x_{e_1}\wedge\cdots\wedge x_{e_j}
 \longmapsto
 \operatorname{sgn}\det(b_{e_1},\ldots,b_{e_j})\,
              \ind_{\cone(b_{e_1},\ldots,b_{e_j})}.
\end{equation}
The determinant is taken in the oriented span, and $\ind$ denotes the
indicator function. Use a separate function space for each span and
identify functions equal almost everywhere there. Send dependent sets to
zero. In degree zero use the identity on the scalar field.

We check that \eqref{e:ind} descends through the circuit relations. These
are generated by the elements $x_A\wedge\partial x_B$ with $B$ a circuit and
$|A|=j+1-|B|$, so that all their terms have degree $j$. If $A$ meets $B$, all
terms are zero or dependent. Otherwise either every term is dependent, or
the $j+1$ columns of $A\cup B$ together have rank $j$ and a unique
dependence up to scale, supported on $B$. Let $c$ be that dependence and
order the columns with $A$ first. The signed maximal minors give the
dependence, so the signs in the image of the relation coincide, up to one
common sign, with the signs of its nonzero coefficients $c_b$, $b\in B$.

It remains to see that the images cancel as functions on the common span.
For a point in the common cone, its nonnegative representations by the $j+1$
columns form a closed segment parallel to the dependence. Both signs occur
in $c$ because the cone admits a strictly positive functional: applying
$\ell$ to $\sum c_ev_e=0$ gives a positive combination of the entries of
$c$. Away from the spans of fewer than $j$ columns, each endpoint of the
segment has precisely one zero coordinate. One vanishes at a positive entry
of the dependence, the other at a negative entry, because the coordinates
that vanish at an endpoint are positive just inside the segment. The point
lies in exactly the two cones obtained by deleting these two columns, since
every other coordinate is positive at both endpoints and hence on the whole
segment. These are exactly the two terms containing the point, and their
signs cancel. Points outside the cone contribute nothing.

Fan cones of the same dimension and span have disjoint relative interiors,
because any two cones of a fan meet in a common face. Their signed
indicators are therefore independent, and so are the corresponding monomials
in the algebra, since \eqref{e:ind} maps them to these indicators.

\begin{proof}[Proof of the inequalities in Theorem~\ref{ma:fan}]
We define a map of chain complexes from the fan groups to the NBC groups,
for $L$ void and for $L$ the boundary. Send each oriented fan face to its
monomial, expanded in the NBC basis. Keep the exterior coefficient in
$\bigwedge^i V^*$ unchanged. Group summands by their span $W$. Straightening
stays in that span. All coefficient spaces in this group are $\bigwedge^i
W^\perp$, where $W^\perp$ denotes the annihilator. Tensoring the independent
images from \eqref{e:ind} with this space gives an injection of each group,
so the map is injective in every chain degree.

Before taking a quotient, the map commutes with deletion, since both
differentials act as $\partial\otimes 1$ in the algebra tensored with
$\bigwedge^i V^*$. In particular the exterior coefficient of a face is still
allowed on each subface because the annihilator grows. Subsets of NBC faces
remain NBC.

Write $\Phi_W$ for the injection on the summands spanning $W$. A face
spanning $W$ lies in the boundary precisely when some nonzero functional
nonnegative on $C$ vanishes on $W$. Thus the boundary subcomplex on either
side consists of the entire summands for the same spans. The induced map in
each relative chain degree is the direct sum of the $\Phi_W$ over the
remaining spans, so it is still injective. We use this decomposition
separately in each chain degree, since the differential can change the span.

Finally there is no incoming differential at degree $d-i$, so the kernels
there are homology groups and the chain injection restricts to an injection
on the two kernels. By Lemma~\ref{l:kernel} these kernels have dimensions
$\RRR_i$, and Lemmas~\ref{l:cm} and~\ref{l:kernel} give both inequalities.
\end{proof}

\sect{Equality and the Radon points}\label{se:equality}
We complete the proof of Theorem~\ref{ma:fan}. As noted after its statement,
conditions 1, 2 and 3 are equivalent. We show that condition 3 implies
condition 4, that condition 4 implies conditions 5 and 3, and that condition
5 implies condition 4.

Assume first that the number of maximal cones equals the number of NBC
bases. In degree $d$ the signed indicators in \eqref{e:ind} now give the
required geometric information. The maximal fan cones have disjoint
interiors, so their classes are independent. Under condition 3 they form a
basis, because the NBC bases index a basis of the algebra in that degree.
Consequently every basis-cone indicator is constant almost everywhere inside
each maximal fan cone. Indeed, expand the monomial of a basis $B$ in the
classes of the maximal cones. Applying \eqref{e:ind} expresses the
indicator of the basis cone as the same combination of signed indicators of
the maximal cones. Every basis cone is closed and is the closure of its
interior. Away from the finitely many fan walls, meaning the proper faces of
maximal cones, an interior point belongs to a maximal cone on whose interior
the constant must be one. The entire closed maximal cone lies in the basis
cone. Taking closures gives the basis cone as a union of fan cones.

\head{Passing to the boundary of a basis cone}
Every independent set extends to a basis. Its cone is a face of that
simplicial basis cone, cut out by a supporting hyperplane of the
\emph{basis cone}: a functional vanishing on the vectors of the independent
set and positive on the other basis vectors. Intersecting the union of fan
cones with this hyperplane takes a face of each included fan cone, so the
independent cone is again a union of fan cones. In particular every
generator ray is present.

Now let $Z$ be a circuit. The two signed parts of $Z$ are independent, so
each of their cones is a union of fan cones. Their cones meet in a single
ray by uniqueness of the dependence up to scale, the ray of the sum of the
vectors of either part. The intersection of two unions of fan cones is a
union of fan cones. Hence this ray belongs to the fan. Its ray uses one
label, so that vector is a positive multiple of the common sum, and in the
section it is the Radon point. This proves condition 4.

\subsection{From the circuit condition to equality}
Call a simplex on $A$ \emph{empty} if all points of $A$ in the closed
simplex are vertices of that simplex. For example, a point on a proper face
other than a vertex prevents emptiness.

\head{Proper intersections}
Suppose every circuit Radon point belongs to $A$. We show that two empty
simplices intersect in their common face, possibly empty. Otherwise take a
point $p$ in the intersection outside the common face and equate its two
convex representations. Cancel matching coefficients of common vertices.
Both sides are still nonempty, because $p$ is outside the common face, and
they have disjoint supports. There is a circuit with its two signs supported
on the respective sides. Indeed take a dependence with these allowed signs,
nonnegative on one support and nonpositive on the other, and with minimal
nonempty support. All its coefficients are nonzero. If there were a second
dependence on that support, independent of the first, a perturbation in one
direction up to the first zero coefficient would give an allowed dependence
with smaller support.

The Radon point of this circuit must lie in $A$. It is a convex combination
of each of two disjoint vertex sets, one inside each simplex. Emptiness of
the original simplices forces it to be a vertex on both sides. A vertex of a
simplex cannot be represented using other vertices. This is a
contradiction.

Now assume condition 4. In a triangulation using all points, every simplex
is empty: a further point of $A$ in a simplex would be a vertex of the
triangulation lying in the relative interior of one of its faces.
Conversely any full-dimensional empty simplex has interior meeting the
interior of a maximal simplex of that triangulation, so the two coincide.
Thus every full-dimensional empty simplex on $A$ belongs to the given
triangulation, and any other triangulation with vertex set $A$ has the same
maximal simplices. Hence the given triangulation is the unique triangulation
with vertex set $A$, which is condition 5.

\head{Spanning by empty simplices}
To get condition 3 directly, use the basis monomials again. Parallel copies,
meaning two labels with proportional vectors, can first be replaced by a
single label since a two-element circuit identifies the corresponding
degree-one classes. Normalize all columns to the section.

Let $B$ be a basis and suppose that the basis simplex on $B$ contains
another point $p\in A$. Write $p=\sum_{i\in I}\lambda_ib_i$ in these
normalized coordinates, with $\lambda_i>0$ and sum one; here $I\subseteq B$.
At least two coefficients occur, because $p$ is not a vertex of the basis
simplex. The circuit on $I\cup\{p\}$, after wedging with the remaining
basis labels, gives a signed expansion of $x_B$ into the classes of $B-i+p$
for $i\in I$. The sets $B-i+p$ are bases, and each new simplex has volume
$\lambda_i$ times the old volume, strictly smaller since $\lambda_i<1$.
This also handles a point on a proper face.

Only finitely many basis simplices occur. Induction on their volumes
expresses every basis monomial in terms of empty basis simplices. Under
condition 4 all these occur in the fan, by the paragraph under \emph{Proper
intersections}. Hence the maximal fan classes span as well as being
independent, which proves condition 3.

\head{Uniqueness implies the circuit test}
Finally assume condition 5. For each basis simplex, start with that simplex
as a triangulation of its own convex hull. Insert all remaining points one
at a time. An exterior point is joined to the strictly visible boundary
simplices of codimension one, those from whose supporting hyperplane it lies
on the outside, keeping the old simplices. An interior or boundary point
lies in the relative interior of a unique simplex, its minimal face, and
subdivides the simplices containing that face by stellar subdivision. Each
step preserves the initial simplex as a union of faces.

Thus every basis simplex is a union of simplices in some triangulation with
all points. If that triangulation is unique, it works for all bases at once.
Coning its simplices to the origin gives a fan as in Section~\ref{se:cone},
and intersecting with supporting hyperplanes as above shows that the ray of
every circuit belongs to it. In the section these rays give the Radon
points, so every Radon point belongs to $A$. Together with the use of all
points this is condition 4. This proves Theorem~\ref{ma:fan}.
\hfill$\square$

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \offset/\flag/\lbl in {0/0/Missing center,4.95/1/Unused center,9.9/2/All points used}{
\begin{scope}[xshift=\offset cm]
\draw[draw=ink,line width=.9pt] (0,0) rectangle (2.35,1.82);
\draw[draw=teal,line width=1pt] (0,0)--(2.35,1.82);
\ifnum\flag=2
 \draw[draw=teal,line width=1pt] (0,1.82)--(2.35,0);
\else
 \draw[draw=rust,dashed,line width=.65pt] (0,1.82)--(2.35,0);
\fi
\foreach \a/\b in {0/0,0/1.82,2.35/1.82,2.35/0}
 \fill[ink] (\a,\b) circle(2.4pt);
\ifnum\flag>0 \fill[rust] (1.175,.91) circle(2.7pt);\fi
\node[font=\sffamily\small,text=ink] at (1.175,-.42) {\lbl};
\end{scope}}
\end{tikzpicture}
\end{center}
\noindent
Dashed diagonals are omitted. The first triangulation has two triangles and
three NBC bases. Adding the center raises the NBC count to four. Only the
third triangulation attains it. For the uniqueness in condition 5 of
Theorem~\ref{ma:fan}, a planar point set has a unique triangulation exactly
when no four of its points span an empty convex quadrilateral, or
equivalently when its visibility graph is crossing-free. Here two points
are adjacent when no other point of the set lies on the segment between
them \cite[Theorem 10]{Abel}.

\sect{The two bounds for root polytopes}\label{se:root}
We return to the signed columns $a_e$ of Section~\ref{se:intro}. We now use
$b_e$ for the original unsigned columns only. Choose any total order on $E$
and form $\Delta$ using the signed columns. They form a finite list to which
Sections~\ref{se:cone} and~\ref{se:equality} apply, with $\ell$ a linear
functional strictly positive on all of them. We keep the notation of those
sections for this list. Thus $C=\cone(a_e:e\in E)$, $A=\{a_e/\ell(a_e):e\in
E\}$ is the normalized point set, and a circuit $Z$ has sign classes $Z^+$
and $Z^-$ and a Radon point.

\head{The two polynomials of the NBC complex}
The Tutte polynomial has the rank expansion
$T_M(x,y)=\sum_{J\subseteq E}(x-1)^{d-r(J)}(y-1)^{|J|-r(J)}$.
Setting $y=0$ and $x=t^{-1}$ gives
$H_M(t)=(-1)^d\sum_{J\subseteq E}(-1)^{|J|}t^{r(J)}(t-1)^{d-r(J)}$.
Together with the classical broken-circuit cancellation \cite{Br} this
gives
\begin{equation}\label{eq:nbc}
 H_M(t)=t^d H(\Delta,\varnothing_{\rm v};t^{-1}),
 \qquad S_\sigma(t)=H(\Delta,\Delta_\partial;t).
\end{equation}
For both identities, we reduce a sum over all subsets of $E$ to NBC sets.
Given a selected set $J$, toggle the greatest label $e$ whose column lies in
the span of the selected columns with labels strictly larger than $e$: delete
$e$ from $J$ if it belongs to $J$ and add it otherwise. This rule is an
involution wherever it applies, since the selected larger columns and the
greatest label in their span are unchanged. It preserves the span, hence the
rank and the condition $J\in\mathcal D$, and changes the sign. A toggle is
possible exactly when a broken circuit is present. In one direction, if $e$
can be toggled, the columns of $J$ together with $a_e$ are dependent, and a
circuit among them either lies in $J$ or consists of $e$ and larger labels.
In the other direction, if $J$ contains $Z\setminus\{z\}$ for a circuit $Z$
with least element $z$, then $a_z$ lies in the span of larger selected
columns. The remaining sets are independent, and on an NBC set the rank is
the cardinality and $J\in\mathcal D$ means $J\notin\Delta_\partial$. In
particular both right-hand sides of \eqref{eq:nbc} are independent of the
order.

\head{Why every column occurs}
Each $a_e$ is a vertex of $P_\sigma$. Suppose not, and write it as a
nonnegative combination of the other columns with total weight at most one.
Choose a representation of minimum total weight and then minimum support.
Its support is independent, since a dependence allows a perturbation that
decreases either the weight or the support: if the dependence has nonzero
total weight, move in the direction that lowers it; if every dependence on
the support has total weight zero, move in either direction to the first
zero coefficient. Extend this independent set to a basis. Its determinant is
$\pm1$, so the coefficients of $a_e$ are integral. Being nonnegative with
total weight at most one, the representation has a single coefficient one,
contradicting simplicity.

\head{The radial fan}
Acyclicity places zero at a vertex of $P_\sigma$. We build one fan to which
Theorem~\ref{ma:fan} applies, by pulling the vertex zero first in a
triangulation of $P_\sigma$. More explicitly, triangulate the facets of
$P_\sigma$ avoiding zero compatibly by a common vertex order, meaning that
each facet is triangulated by pulling its vertices in one fixed global
order, and cone each simplex to zero. On each ray of $C$ the farthest point
of $P_\sigma$ lies on one of these facets, so the resulting cones cover $C$
and give a fan $\TT$ on $C$. Every vertex other than zero lies on a facet
avoiding zero, because the facets through a vertex meet in that vertex alone
and cannot all contain zero. So the fan uses every column. Every full
simplex, meaning every simplex with $d$ nonzero vertices, is unimodular
since its nonzero vertices are a basis.

We compute $I_\sigma$ from this triangulation. For each face with nonzero
vertices indexed by $J\in\TT$, count lattice points in relative interiors of
dilates. The full simplices triangulate $P_\sigma$, so the lattice points of
$kP_\sigma$ are counted once if we count, for every face $J$ of the fan, the
points in the relative interior of $k\conv(a_e:e\in J)$ and of
$k\conv(0,a_e:e\in J)$. Each of these is a unimodular simplex, being a face
of a unimodular full simplex. Its interior lattice points are its positive
integral barycentric combinations, so the simplex with zero adjoined
contributes $\sum_{k\ge1}\binom{k-1}{|J|}t^k=(t/(1-t))^{|J|+1}$, and its
face omitting zero contributes $(t/(1-t))^{|J|}$. The empty face accounts
for $k=0$. Hence
\begin{align}
 I_\sigma(t)
   &=\sum_{J\in\TT}t^{|J|}(1-t)^{d-|J|}
     =t^d H(\TT,\varnothing_{\rm v};t^{-1}) \label{eq:ball}\\
   &=H(\TT,\TT_\partial;t). \notag
\end{align}
For the last equality expand $t=1+(t-1)$ in the first sum. The total
coefficient of $(t-1)^{d-|A|}$ is
$\sum_{J\supseteq A}(-1)^{d-|J|}\binom{|J|}{|A|}$, summed over the faces
$J$ containing $A$. We assign to each fixed $A\in\TT$ the number
$\sum_{J\supseteq A}(-1)^{d-|J|}$. Summed over the faces $A$ of any one
size, these numbers give that total coefficient, because a face $J$ has
$\binom{|J|}{|A|}$ subfaces of a given size. The assigned number is, up to
sign, the reduced Euler characteristic of the link of $A$, with the empty
face of the link counted with sign $-1$. By the Euler characteristic of the
link, this equals one for an interior face and zero for a boundary face. The
two links are respectively a sphere and a ball. Hence only the faces outside
$\TT_\partial$ remain, each with coefficient one.

\begin{proof}[Proof of Theorem~\ref{th:coeff}]
By \eqref{eq:ball} and \eqref{eq:nbc},
\[
 I_\sigma=t^dH(\TT,\varnothing_{\rm v};t^{-1})=H(\TT,\TT_\partial;t),\qquad
 H_M=t^dH(\Delta,\varnothing_{\rm v};t^{-1}),\qquad
 S_\sigma=H(\Delta,\Delta_\partial;t).
\]
All four polynomials compared in Theorem~\ref{ma:fan} have degree at most
$d$, and replacing a polynomial by $t^d$ times its value at $t^{-1}$
reverses a list of $d+1$ coefficients. So reversing both ordinary
coefficient lists in length $d+1$ turns the inequalities of
Theorem~\ref{ma:fan} into the two bounds in Theorem~\ref{th:coeff}. At one,
the left side counts unimodular full simplices and hence gives
$\operatorname{Vol}(P_\sigma)$. Either upper bound gives $T_M(1,0)$: this
is the value of $H_M$ at one by definition, and $S_\sigma(1)$ counts the
NBC bases outside the boundary, which are all the NBC bases since no basis
lies in a proper face of $C$. Thus equality of volumes gives equality of
both polynomials by nonnegativity of the differences. Together with the
equivalence of conditions 1 and 2 in Theorem~\ref{ma:fan}, this proves that
equality in either comparison, equality in both and attainment of the volume
bound are equivalent.

For any circuit $Z$, the cones on its two parts meet in the ray of $w_Z$.
In a unimodular basis extending $Z^+$, the coordinates of $w_Z$ are zeros
and ones. It is therefore primitive, as is each column. The Radon point
belongs to the normalized set $A$ exactly when a column generates its ray.
By primitivity this means $w_Z$ is a column. Apply condition 4 of
Theorem~\ref{ma:fan}.
\end{proof}

\sect{Which matroids admit equality?}\label{se:class}
As in Section~\ref{se:intro}, an acyclic signing is \emph{extremal} if it
attains $T_M(1,0)$. The
components of a matroid are its equivalence classes for the relation of
being equal or belonging to a common circuit. A coloop, meaning an element
that lies in no circuit and hence in every basis, is a component by itself.
The spans of the components form a direct sum of $\RR^d$. Thus acyclicity
and the circuit test hold component by component, so a signing is extremal
exactly when its restriction to each component is extremal. For acyclicity,
positive functionals on the summands add to one on their sum. For the
circuit test, every circuit lies in one component, and a nonzero circuit sum
cannot be a column of another summand.

Each component inherits the hypotheses made on $M$: it is simple and
regular, and it has at least three elements unless it is a coloop. A basis
of a component extends to a basis of $M$, so the induced lattice on its span
is generated by that component basis. In these coordinates the component has
a totally unimodular representation. Any nonzero square minor can be
completed by complementary basis columns to a full determinant, up to sign,
and the latter is $\pm1$.

\begin{lem}\label{lem:root}
Suppose $M$ is connected, $|E|>1$, and the signing is extremal.
There is a unique element $p$ of greatest value under every linear
functional strictly positive on the columns. For every circuit
$Z$ through $p$,
\begin{equation}\label{eq:great}
                         a_p=\sum_{f\in Z-\{p\}}a_f .
\end{equation}
The ray of $a_p$ lies in the interior of $C$, and the section of
the radial fan is a cone with apex at the point of $p$.
\end{lem}
\begin{proof}
Fix one positive functional and take a maximizing element $p$. Let $Z$ be a
circuit through $p$, with $p$ in the sign class $Z^+$; the other case is
symmetric. The side $Z^+$ of the signed relation cannot contain another
element. Otherwise $w_Z$ would have strictly greater value than $a_p$,
although it is a column, since an extremal signing satisfies the circuit
test of Theorem~\ref{th:coeff}. This proves \eqref{eq:great}. Each $f\ne p$
belongs to some circuit through $p$, because $M$ is connected and has more
than one element. Since circuits have at least three elements, by
simplicity, \eqref{eq:great} gives strict inequality between $p$ and $f$
for every positive functional. So $p$ is the greatest element under every
such functional, and it is unique.

Average the expressions in \eqref{eq:great} over these circuits. This
expresses $a_p$ as a strictly positive combination of all the other
columns, which span because $p$ is not a coloop. Hence $a_p$ is interior.

For any basis $B$ omitting $p$, apply \eqref{eq:great} to the fundamental
circuit of $p$ with respect to $B$. The ray of $a_p$ then lies in the basis
cone on $B$, in the relative interior of a face of dimension at least two.
If $B$ generated a maximal fan cone, that ray, being a cone of the fan,
would be a face of the maximal cone, hence one of its rays. This is a
contradiction. Hence no basis omitting $p$ can generate a maximal fan cone.
So every maximal cone contains the ray of $a_p$, and the section of the
radial fan is a cone with apex at the point of $p$.
\end{proof}

\begin{cor}\label{co:sym}
If an extremal signing exists, $H_M$ is palindromic.
\end{cor}
\begin{proof}
Work component by component. In a nontrivial connected component of rank
$r$, the section is a cone on the link of an interior vertex. The link is a
triangulated $(r-2)$-sphere. Coning preserves the ordinary $h$-polynomial,
which here equals the broken-circuit polynomial by
Theorem~\ref{th:coeff}. The $h$-polynomial of a sphere is palindromic of
degree $r-1$. Indeed the expansion in \eqref{eq:ball} now gives one for
every face, including the empty face. A coloop has polynomial one. The
result follows by multiplication over components using the rank expansion
of $T_M$.
\end{proof}

\subsection{Building the extremal signings}
We use the following part of Le's theorem
\cite[Theorem 1.2]{Le}. For a simple matroid $M$, the polynomial
$H_M$ is palindromic if and only if each component is a coloop
or an iterated parallel connection of circuits of size at least
three. For factors meeting in a single element $g$, the parallel
connection used here has the old circuits of either factor and
the sets $(Z_1\cup Z_2)-\{g\}$ for circuits $Z_i$ through $g$
in the respective factors.

Consider one nontrivial component with such a decomposition.
Represent each initial circuit by a polygon with those edge labels.
Glue the two graphs in each parallel connection along their common
edge, making no other identifications. The cycles of the result
are precisely the stated circuits. A cycle using both sides of
the gluing consists of two paths between the ends of the common
edge, one from each side. This constructs an auxiliary graph for
the matroid. We retain the given matrix for all calculations with signs.

\head{Starting with any edge}
Let $\mathcal Z$ be the set of initial polygons. The bipartite
incidence graph with nodes $\mathcal Z\sqcup E$ and incidences
$f\in Z$ is a tree.
Initially each polygon gives a star and each
gluing identifies a single element node of two trees. Choose
any element $p$ as root. For a polygon $Z$ let $g(Z)$ be the
neighbor toward $p$, its \emph{parent}, and put $U_Z=Z-\{g(Z)\}$;
the elements of $U_Z$ are the \emph{children} of the polygon.

Starting with the edge $p$, attach the polygons in any order
with parents before children, meaning that a polygon is attached only
once its parent edge is present. Each new polygon meets the previous
graph precisely in its parent edge and the ends of that edge.
Indeed the tree ensures that this is the only shared edge. At most $|Z|-2$
vertices can be introduced. The original assembly
has exactly $2+\sum_{Z\in\mathcal Z}(|Z|-2)$ vertices, so every
step in the new order must achieve that maximum.

\begin{lem}\label{lem:build}
For each root $p$ and either sign of $b_p$ there is exactly one
extremal signing for which $p$ is greatest. It is determined by
\begin{equation}\label{eq:branch}
                  a_{g(Z)}=\sum_{f\in U_Z}a_f
                    \qquad (Z\in\mathcal Z).
\end{equation}
\end{lem}
\begin{proof}
Process the polygons from the root outward. Given the parent's sign,
the unique circuit relation up to scale, with coefficients $\pm1$,
fixes every child's sign in \eqref{eq:branch}. Each nonroot element
is a child exactly once, so the signs are determined by the sign of
$b_p$.

To see acyclicity, give $p$ height one and
split each parent height equally among the children of the polygon
being processed. These positive heights are values of a linear
functional. Indeed the polygon relations are independent, since each
introduces new edges, and their number is the nullity. Each polygon
adds $|Z|-1$ edges and $|Z|-2$ to the rank. The heights therefore
annihilate the entire space of relations. All child heights are
strictly smaller than the parent height under any positive functional,
because the parent's value is the sum of the values of its children by
\eqref{eq:branch}. Following the tree outward, $p$ is greatest.

The circuit test follows by induction during the assembly.
A newly added polygon has sum $a_{g(Z)}$. Every other new cycle
replaces the parent edge in an old cycle by the new path $U_Z$.
Substitution of \eqref{eq:branch} in the old signed circuit relation
gives the new relation with the same sum on the two sides.
The column realizing that sum remains available, even if it is
no longer on the cycle. This proves extremality.

For uniqueness, let $p$ be greatest in an extremal signing. A polygon
incident to $p$ satisfies \eqref{eq:branch} by \eqref{eq:great}.
At any later polygon with parent $g\ne p$ there is an old cycle
through $p$ and $g$. Follow the incidence path from $p$ to $g$,
starting with the first polygon and replacing each successive
shared edge by the next polygon's other path. Replacing $g$ in
this old cycle by $U_Z$ gives another cycle through $p$.
Subtract the two instances of \eqref{eq:great} to get
\eqref{eq:branch}. This forces every sign.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:count}]
The volume inequality is Theorem~\ref{th:coeff} at one.
Corollary~\ref{co:sym} gives necessity: if an extremal signing exists,
$H_M$ is palindromic. Conversely let $H_M$ be palindromic. Le's theorem
supplies the decompositions above, component by component. By
Lemmas~\ref{lem:root} and \ref{lem:build} the choices on a
nontrivial component are in bijection with a label and its sign,
$2|E_i|$ in all. A coloop has two choices, which is again $2|E_i|$.
Multiplication over components proves the formula.
\end{proof}

\begin{cor}\label{co:triang}
For an extremal signing the section of the radial fan is itself a
broken-circuit complex for some order. For the polygon pieces above,
taken across all components, its ordinary $h$-polynomial is
\[
           I_\sigma(t)=H_M(t)=S_\sigma(t)
                    =\prod_{Z\in\mathcal Z}(1+t+\cdots+t^{|Z|-2}).
\]
\end{cor}
\begin{proof}
Order each component from its root, putting new edges after old
edges, and concatenate the orders. The minimal broken circuits are
exactly the disjoint sets $U_Z$. Each is obtained from its polygon.
Every other broken circuit contains one of them: when a new path replaces
an old edge in a cycle, the resulting cycle
still has old edges, so its least edge is old. Its broken circuit
therefore contains the whole new path. This proves the assertion
by induction.

No cone of the fan can contain $U_Z$ among its generators. By
\eqref{eq:branch} the ray of the parent would then lie inside the
cone on these independent generators without being one of its
extreme rays. Thus the fan complex is contained in the NBC complex.
They are pure of the same dimension with the same number of facets,
by condition 3 of Theorem~\ref{ma:fan}, so they coincide. The NBC complex
is the join of the simplex on the
roots with the boundaries of the simplices on the $U_Z$.
The product follows by multiplying the ordinary $h$-polynomials
in this join.
\end{proof}

\sect{Graphs and examples}\label{se:examples}
For an orientation $D$ of a finite simple graph $G$, take the
incidence columns $a_{uv}=\mathbf e_v-\mathbf e_u$ for $u\to v$, where
$\mathbf e_v$ is the unit vector at $v$.
Delete one coordinate in each connected component to obtain a
full row rank totally unimodular matrix. It has no zero or proportional
columns, so it represents a simple regular matroid, the cycle matroid of
$G$, and the signings of that matroid are the orientations of $G$.
Acyclicity is equivalent to the existence of a strictly increasing
potential, a function on the vertices that increases along every arc, as is
seen by a topological ordering. Such a potential is positive on the columns.

For a connected graph, a subset of the arcs lies on a
proper face of the cone exactly when it misses a directed cut. Here a
\emph{directed cut} is the set of arcs that leave a nonempty proper set of
vertices that no arc enters. The indicator of the head shore is a
supporting potential. In the other direction, threshold a nonconstant
weakly increasing potential constant on the selected arcs. Thus
$\mathcal D$ consists of the dijoins, the sets meeting every directed cut.

A \emph{block} is a maximal subgraph with no cut vertex; it is a bridge, an
isolated vertex or a maximal 2-connected subgraph.
A \emph{ring graph} \cite[Definition 2.6]{GRV} is a graph in which
each block other than a bridge or an isolated vertex is built from
a cycle by repeatedly adding a path of length at least two between
adjacent vertices, with all internal vertices new.

\begin{cor}\label{co:graph}
A graph with at least one edge admits an extremal acyclic orientation
if and only if it is a ring graph. If its blocks with edges have
$m_1,\ldots,m_s$ edges, a ring graph has exactly $\prod_i(2m_i)$
extremal orientations. For any acyclic orientation, equality holds
if and only if every simple cycle has just one source and one sink
on that cycle and the graph contains the arc from this source to
this sink, possibly as a chord.
\end{cor}
\begin{proof}
A graph admits an extremal acyclic orientation if and only if the
broken-circuit polynomial of its cycle matroid is palindromic, by
Theorem~\ref{th:count}. So we must characterize the graphs for which this
happens.

The components of the cycle matroid are the edge sets of the
nontrivial blocks, including single bridges. Indeed edges of a cycle
lie in one block, and two edges of a 2-connected block lie on a
common cycle, as one sees by subdividing them and taking two
internally disjoint paths between the new vertices. So we may treat one
block at a time.

The construction of a ring graph gives the parallel connections
directly: adding a path of length at least two between adjacent vertices is
gluing a polygon along an existing edge. Conversely suppose the cycle matroid
of a block admits the polygon assembly of Section~\ref{se:class}. Use the
same labels in the given graph. Each polygon is a simple cycle there.
Every prefix of the assembly is connected on its incident vertices
because consecutive additions share an edge with the previous
union. The rank increases by $|Z|-2$ when polygon $Z$ is added,
as in the auxiliary graph. The rank of a connected edge set is
one less than its number of incident vertices. Exactly $|Z|-2$
new vertices therefore occur, so the new polygon shares with the earlier
graph exactly the ends of its parent edge. This proves the ring graph
description for the given graph, even if its drawing differs from the
auxiliary graph. The count follows from Theorem~\ref{th:count} and Le's
theorem, the blocks being the components.

For the last assertion, fix an acyclic orientation and a simple cycle.
Traverse the cycle and put the agreeing arcs on one side and the
opposing arcs on the other. In full incidence coordinates the
common sum has entry $-1$ at each source of the cycle, $1$ at each sink and
zero elsewhere. Restoring deleted coordinates is unambiguous
since the sum in each component is zero. The sum is an arc column
precisely under the stated condition. The circuits of a cycle matroid are
the simple cycles, so the circuit test concerns exactly these sums.
Apply Theorem~\ref{th:coeff}.
\end{proof}

\head{Two triangles sharing an edge}
There are ten extremal orientations of the graph below. The common
edge gives two choices and the outer edges give eight. The first
two drawings show the two types. In the third, the outer cycle
has two sources. Although each triangle passes the test separately,
the outer cycle fails it.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \offset/\flag/\lbl in {0/0/Shared edge,5/1/Outer edge,10/2/Two sources}{
\begin{scope}[xshift=\offset cm]
\node[dot] (u) at (0,0) {$u$};
\node[dot] (v) at (2.65,0) {$v$};
\node[dot] (x) at (1.325,1.12) {$x$};
\node[dot] (y) at (1.325,-1.12) {$y$};
\ifnum\flag=0
 \draw[hi] (u)--(v);
 \draw[ar] (u)--(x); \draw[ar] (x)--(v);
 \draw[ar] (u)--(y); \draw[ar] (y)--(v);
\else
 \draw[ar] (u)--(v);
 \draw[ar] (x)--(u);
 \ifnum\flag=1
  \draw[hi] (x)--(v); \draw[ar] (u)--(y); \draw[ar] (y)--(v);
 \else
  \draw[ar] (x)--(v); \draw[ar] (y)--(u); \draw[ar] (y)--(v);
 \fi
\fi
\node[font=\sffamily\small,text=ink] at (1.325,-1.87) {\lbl};
\end{scope}}
\end{tikzpicture}
\end{center}
\noindent
The highlighted arc is the root of the corresponding assembly.
In the first drawing the outer cycle has its source at $u$ and its sink at
$v$, so it needs its chord $u\to v$.
Both extremal types have $I_\sigma(t)=(1+t)^2$, as
Corollary~\ref{co:triang} predicts for two triangles.

\head{Why both coefficient bounds matter}
Neither coefficient bound implies the other. Orient $C_4$ from one
bipartition class to the other, and $K_4$ transitively.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Orientation & $I_\sigma(t)$ & $H_M(t)$ & $S_\sigma(t)$\\
\midrule
Alternating $C_4$ & $1+t$ & $1+t+t^2$ & $1+2t$\\
Transitive $K_4$ & $1+3t+t^2$ & $1+3t+2t^2$ & $1+4t+t^2$\\
\bottomrule
\end{tabular}
\end{center}
\noindent
For $C_4$ the two perfect matchings give the same column sum.
For $K_4$ the lattice counts in dilations zero through three are
$1,7,23,54$. The interior NBC counts in sizes one through three
are $1,6,6$. In both examples $S_\sigma$ is the larger bound in degree one
and the smaller in degree two. To compare in degree two alone, join two such
squares at one vertex. Both bounds multiply over blocks by their
subset expansions, so $H_M=(1+t+t^2)^2$ and $S_\sigma=(1+2t)^2$.
The coefficients of $(H_M,S_\sigma)$ in degree
two are then $(3,4)$, compared with $(2,1)$ for $K_4$.

\sect{Can one orientation maximize every coefficient?}\label{se:greatest}
We now ask for a greatest polynomial in a fixed class of
orientations. For a ring graph
the greatest acyclic polynomial is $H_M$ by Theorems~\ref{th:count}
and~\ref{th:coeff}: an extremal orientation attains it, and no orientation
goes beyond it. We also consider \emph{all} orientations,
allowing directed cycles. For connected graphs use $I_D$ from
\eqref{eq:S} for the arc matrix of $D$ with one row deleted.

\begin{main}[Two sharp thresholds]\label{th:threshold}
Among connected simple graphs the least order with no greatest
polynomial is seven for acyclic orientations and five for all
orientations. In the latter case the only five-vertex example up
to isomorphism is $K_{2,3}$. For acyclic orientations, every order
$n\ge7$ admits a planar 2-connected example where the coefficients
of $t^2$ and $t^{n-2}$ cannot be maximized together. The small
orders are checked by finite enumeration.
\end{main}
\noindent
In the acyclic examples reversing a single edge switches between
the two maxima. We first prove the conflict directly.

\head{The family}
Fix $k\ge1$. Take two squares meeting only at $u$, with paths
$u x_i v$ and $u y_i w$ for $i=1,2$. Join $w$ to $v$ by a path
of length $k$ with new internal vertices. Write $G_k$ for this graph.
It has $n=k+6$ vertices, rank $d=n-1$ and $m=d+3$ edges. It is
planar and 2-connected. Indeed start with the cycle through $x_1$,
$y_1$ and the joining path, then add the two remaining paths as
ears. The graph is bipartite for even $k$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \offset/\flag in {0/0,7.65/1}{
\begin{scope}[xshift=\offset cm]
\node[dot] (w) at (-2.58,0) {$w$};
\node[dot] (u) at (0,0) {$u$};
\node[dot] (v) at (2.58,0) {$v$};
\node[dot] (y1) at (-1.29,.94) {$y_1$};
\node[dot] (y2) at (-1.29,-.94) {$y_2$};
\node[dot] (x1) at (1.29,.94) {$x_1$};
\node[dot] (x2) at (1.29,-.94) {$x_2$};
\draw[ar] (w) to[out=-78,in=-102,looseness=1.18] (v);
\draw[ar] (u)--(x2); \draw[ar] (x2)--(v);
\draw[ar] (u)--(y2); \draw[ar] (y2)--(w);
\draw[hi] (x1)--(u); \draw[hi] (x1)--(v);
\ifnum\flag=0
 \draw[hi] (y1)--(u); \draw[hi] (y1)--(w);
 \node[font=\sffamily\small,text=ink] at (0,-2.61) {Largest coefficient of $t^2$};
\else
 \draw[ar] (u)--(y1); \draw[ar] (y1)--(w);
 \node[font=\sffamily\small,text=ink] at (0,-2.61) {Largest coefficient of $t^{n-2}$};
\fi
\end{scope}}
\end{tikzpicture}
\end{center}
\noindent
The lower arc represents the path from $w$ to $v$, directed throughout
toward $v$. The two drawings differ only on the edge $uy_1$.

\head{Maximizing the quadratic coefficient}
Write $L(j)=|jP_\sigma\cap\ZZ^d|$. The triangulation in
\eqref{eq:ball} gives $L(1)=m+1$ and shows that $L(2)$ counts
distinct sums of two members of $\{0\}\cup\{a_e:e\in E\}$, with
repetition allowed. There are at most $\binom{m+2}{2}$ such sums, and
expanding the definition of $I_\sigma$ in \eqref{eq:S} gives the coefficient
of $t^2$ as
\[
 [t^2]I_\sigma=L(2)-(d+1)(m+1)+\binom{d+1}{2}
          \ \le\ \binom{m+2}{2}-(d+1)(m+1)+\binom{d+1}{2}=6 .
\]
Equality requires all these unordered sums to be distinct. A
collision gives a nonzero dependence on at most four edges after
cancellation. The only cycles of length at most four are the two
squares. A collision must therefore use four distinct columns, two
on each side. Conversely any square with two arcs agreeing and two
opposing a traversal gives such a collision.

The left drawing is acyclic and has a three-to-one split on each
square, so six is attained. In any maximizing orientation each
square must have this split. For an acyclic orientation of a square is
either this split or an alternating one, and the alternating split gives a
collision. Exactly one of $x_1,x_2$ must then be a source or a sink, and so
must exactly one of $y_1,y_2$. These are also sources or sinks
of the whole graph since they have degree two. They are nonadjacent.

\head{Maximizing the coefficient of degree $n-2$}
By the last expression of \eqref{eq:ball}, $[t^{d-1}]I_\sigma$
counts interior rays, meaning the columns $a_e$ in the interior of the
cone: only the terms with $|J|=1$ reach that degree, and the coefficient
there is one exactly for interior faces. These are precisely the individual
arcs meeting every directed cut. Such an arc must start at the unique
source and end at the unique sink, by the cuts isolating sources
and sinks. Conversely, when the source and sink are unique, each
directed cut separates them. Its tail shore contains a source and
its head shore contains a sink, as follows by tracing paths in the
finite acyclic graph. Thus the coefficient is at most one. The
right drawing attains one, with unique source $x_1$, unique sink
$v$ and arc $x_1\to v$.

So an orientation maximizing this coefficient has a unique source and a
unique sink joined by an arc. If the two forced vertices have the same
type, uniqueness fails. If one is a source and the other a sink, they lack
the required arc, since they are nonadjacent. This proves the infinite
family in Theorem~\ref{th:threshold} without computation: no acyclic
orientation of $G_k$ maximizes both coefficients, while each maximum is
attained.

\head{Verifying the lower orders}
A one-vertex graph has polynomial one. For each larger order
under consideration, enumerate the connected simple graphs on
$[n]$. Even with directed cycles, $I_D$ has nonnegative coefficients
and degree at most $d=n-1$ by \cite[Theorem 2.1]{St}. Its value
at one is the normalized volume, by comparing leading terms in
the Ehrhart polynomial. Write $h(D)$ for the coefficient vector
indexed by $0,\ldots,n-1$. Such a vector is greatest exactly when it
equals the componentwise maximum over its class.

We compute $h(D)$ from lattice point counts. Write $P_D$ for the root
polytope of $D$. Use full incidence coordinates and
form these sets of vectors, discarding repetitions.
\[
 B_0=\{\mathbf 0\},\qquad
 B_j=B_{j-1}\cup\{b+\mathbf e_v-\mathbf e_u:
                b\in B_{j-1},\ u\to v\text{ in }D\}.
\]
Then $L(j)=|B_j|$. Indeed, given a lattice point in $jP_D$,
minimize the sum of nonnegative arc weights representing it.
The constraints use the incidence matrix and an integral right side.
A basic optimum is integral by total unimodularity, and its sum is
at most $j$. This works even with directed cycles. So every lattice point
in $jP_D$ is a sum of at most $j$ arc vectors, and these are the elements
of $B_j$. Thus
\[
 h_i(D)=\sum_{j=0}^i(-1)^j\binom nj |B_{i-j}| .
\]
For each graph take the componentwise maximum over the chosen
orientations and check whether one vector equals this maximum.

For acyclic orientations compute the vector of the orientation
from smaller to larger label on every labeled graph. Looking up
this vector on all $n!$ relabelings of a graph covers every acyclic
orientation by topological ordering. For unrestricted orientations
choose either direction independently for every edge.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Number of vertices & 2 & 3 & 4 & 5 & 6\\
\midrule
Connected labeled graphs & 1 & 4 & 38 & 728 & 26,704\\
Without a greatest polynomial, acyclic & 0 & 0 & 0 & 0 & 0\\
\midrule
Unrestricted orientations tested & 2 & 20 & 624 & 55,248 & ---\\
Without a greatest polynomial, unrestricted & 0 & 0 & 0 & 10 & ---\\
\bottomrule
\end{tabular}
\end{center}
\noindent
Both failure rows count graphs. A dash means the case was not
needed. The ten exceptions are precisely the labeled copies of
$K_{2,3}$. Its two maximal vectors are $(1,2,2,2,1)$ and
$(1,2,3,2,0)$, so neither dominates the other. Section~\ref{se:paths}
gives a direct proof of this last assertion. This completes
Theorem~\ref{th:threshold}.

\head{Reproduction}
The small-order enumerations above are part of the proof.
Run \texttt{python3 -B anc/verify.py} from the source directory
with Python 3.10 or later and a C++17 compiler (\texttt{g++}).
The acyclic and unrestricted searches are in
\texttt{check\_coefficient\_max.cpp} and
\texttt{check\_orientation\_extrema.py}, respectively.
A second calculation for acyclic orientations enumerates each
isomorphism type just once and counts allowed supports by the
cycle rule below, that is, by \eqref{eq:support}. Of the 142 types on two
to six vertices, all
admit a greatest polynomial but only 73 attain $H_M$. Of the
19,716 acyclic orientations on these representatives, 5,328 give
a greatest polynomial and 2,066 attain $H_M$.

\head{Additional checks}
For $G_1$ the 342 acyclic orientations give twelve distinct
polynomials. For $G_2$ there are 734 acyclic orientations and
nineteen polynomials. Direct lattice counts and the cycle rule
agree on both maximal polynomials and their multiplicities for
each graph. The formulas for all $k$ will be proved in
Appendix~\ref{app:table}.

The following tests illustrate Theorem~\ref{ma:fan}.
The verification code checks 4,705 fans on 458 spanning subsets of the $3$
by $3$ grid. Exactly 142 fans attain the bound. Further examples test
repeated rays and the maps of the relative chain complexes.

\sect{Two-edge paths between two poles}\label{se:paths}
Contracting the joining path of $G_k$ gives $K_{2,4}$, the graph
in \cite[Example 3.4]{KT}. On this graph the answer changes when
directed cycles are allowed, as Theorem~\ref{th:poles} below shows.
We compute the two answers for every
$K_{2,m}$ with $m\ge3$ and use the same path count for $G_k$.

\head{A cycle rule for any orientation}
Let $D$ be an orientation of a connected graph of rank $d$.
Fix a priority order on its arcs. In each simple cycle take the two
sets of arcs agreeing and disagreeing with a traversal. Forbid the
larger set, breaking a tie by forbidding the set containing the
highest priority arc of the cycle. Call a support allowed if it
contains no forbidden set. On a directed cycle this forbids the
entire cycle. Write $\mathcal F$ for the family of allowed supports. Then
\begin{equation}\label{eq:support}
   I_D(t)=(1-t)^d\sum_{J\in\mathcal F}
                    \left(\frac{t}{1-t}\right)^{|J|}.
\end{equation}
This is the standard cycle reduction for incidence matrices.
See \cite[Proposition 4.3]{GRV} for the universal Gr\"obner basis
and \cite[Proposition 4.6]{KTm} for the related circuit signatures.

The rule describes the supports that occur in least representations. To
prove it, order nonnegative integer arc weights $f$ first by total
weight and then lexicographically in decreasing priority. Fix a net vector, the product of the incidence matrix with the weights,
and call the weights with this net vector its representations. A least
representation cannot contain
a forbidden set, since
subtracting one on that set and adding one on the opposite side
gives a better representation of the same vector. Conversely, if $g$
improves $f$ for the same net
vector, decompose $f-g$ into signed simple cycles with compatible
signs: reverse the negative arcs and split the resulting integral
circulation into cycles. At least one
summand is positive in the additive order, so its forbidden side
is contained in the support of $f$. This proves the equivalence.
The least representations of weight at most $j$ count $L(j)$ by
the integrality argument above. Summing positive multiplicities on
each support, so that a support $J$ contributes
$\left(\frac{t}{1-t}\right)^{|J|}$, and allowing unused capacity, which
cancels one factor $1-t$, gives \eqref{eq:support}.

\head{An ordered list of paths}
Call the two-edge paths between the poles of $K_{2,m}$ the
\emph{arms}. Fix a direction between the poles and call an arc
\emph{forward} if it points that way and \emph{backward} otherwise. Sort
the arms
by the numbers $x_1\le\cdots\le x_m$ of their forward arcs.
Every simple cycle consists of two arms. For the cycle through arms
$i<j$, forbid the backward arcs of $i$ together with the
forward arcs of $j$. This side has size $2-x_i+x_j\ge2$ and is the
larger side unless $x_i=x_j$.
For ties in a group with $x_i=x_j>0$, the forbidden side must contain
the highest priority arc. So give all forward arcs
priority over all backward arcs in that group and prefer later
arms among the forward arcs. In the zero group prefer earlier
arms. These requirements are compatible, and any priority order
meeting them specifies consistent priorities for all ties.

Every simple cycle uses exactly two arms, so the rule is now
completely stated. For a fixed support,
say a part of an arm is \emph{complete}
if the support contains every arc of that part. An empty part
is always complete. A support contains the forbidden side of the cycle
through arms $i<j$ exactly when the backward part of arm $i$ and the
forward part of arm $j$ are complete. A support is allowed precisely when no
complete backward part precedes a complete forward part.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
 smallpoint/.style={circle,draw=ink,fill=white,minimum size=3.3mm,inner sep=0pt},
 patharc/.style={ar,draw=teal},
 backarc/.style={ar,draw=rust}]
\foreach \offset/\flag/\lbl in {0/0/Acyclic maximum,5.1/1/Two opposite paths,10.2/2/Three directed paths}{
\begin{scope}[xshift=\offset cm]
\node[smallpoint] (l) at (-1.68,0) {};
\node[smallpoint] (r) at (1.68,0) {};
\node[smallpoint] (a) at (0,1.14) {};
\node[smallpoint] (b) at (0,0) {};
\node[smallpoint] (c) at (0,-1.14) {};
\draw[patharc] (l)--(a); \draw[patharc] (a)--(r);
\ifnum\flag=0
 \draw[patharc] (l)--(c); \draw[patharc] (c)--(r);
\else
 \draw[backarc] (r)--(c); \draw[backarc] (c)--(l);
\fi
\ifnum\flag=2
 \draw[patharc] (l)--(b); \draw[patharc] (b)--(r);
\else
 \draw[ar] (b)--(l); \draw[ar] (b)--(r);
\fi
\node[font=\sffamily\small,text=ink] at (0,-1.72) {\lbl};
\end{scope}}
\end{tikzpicture}
\end{center}
\noindent
For $K_{2,3}$ the first orientation maximizes all coefficients
among acyclic orientations. The other two give the incomparable
maximal vectors for unrestricted orientations, with the larger
quadratic coefficient in the middle and the larger degree on the right.

\head{The last complete forward part}
Write $\br{z}=1+\cdots+t^{z-1}$ for $z\ge1$ and $\br{0}=0$.
Let $h$ be the last arm whose forward part is complete.
Each earlier arm must miss a backward arc and each later arm
must miss a forward arc. These conditions suffice: an earlier arm has no
complete backward part and a later arm no complete forward part, so no
forbidden pair occurs. Since the rank is $m+1$, \eqref{eq:support} gives
\begin{align}
 I_D(t)&=(1-t)\prod_j\br{x_j}+\sum_{h=1}^m t^{x_h} B_h(t),
 \label{eq:arms}\\
 B_h(t)&=\prod_{j<h}\br{2-x_j}\prod_{j>h}\br{x_j}.\notag
\end{align}
Indeed, before the rank factor, an arm missing at least one of $z$
specified edges contributes
$(1-t^z)/(1-t)^2=\br{z}/(1-t)$: each of its two arcs is either absent or
carries a positive weight, and the one support containing all $z$
specified edges is excluded. Arm $h$
contributes $t^{x_h}/(1-t)^2$. The first term covers supports with no
complete forward part. For the \emph{first} arm $h$ with a
complete backward part the
restrictions on the other arms are identical, giving the contribution
$t^{2-x_h}B_h(t)$. This second reading will be used in the appendix.

\begin{main}[Complete bipartite graphs with two poles]\label{th:poles}
Let $m\ge3$, $L=1+t$ and let $s$ count the arms that are directed
paths. Put $\delta=1$ if such paths occur in both directions and
$\delta=0$ otherwise. On $K_{2,m}$ the polynomial is
\[
 I_{s,\delta}=
 \begin{cases}
  1+(m-1)t,&s=0,\\
  L^{s-1}\big(1+(m-s)tL+\delta t^2\big),&s>0 .
 \end{cases}
\]
Among acyclic orientations the greatest polynomial is $I_{m-1,0}$,
attained $4m$ times. Among all orientations the only maximal
polynomials are $I_{m-1,1}$ and $I_{m,1}$, attained respectively
$2m(2^{m-1}-2)$ and $2^m-2$ times. Both have volume $2^m$.
\end{main}
\begin{proof}
The arms fall into three groups according as $x$ is $0$, $1$ or $2$. An arm
with $x=0$ or $x=2$ is a directed path, and an arm with $x=1$ has a source
or a sink in the middle. Reverse all arcs if necessary so that for $s>0$
the zero group is nonempty. This negates the polytope and preserves $I_D$.
The arms are then sorted with the zeros first and the twos last. In
\eqref{eq:arms} the term before the sum then vanishes.
Only the last zero contributes from its group, giving $L^{s-1}$.
Each one contributes $tL^s$. If there are twos, only the first
contributes, giving $t^2L^{s-1}$. When $s=0$ the formula gives
$1-t+mt$.

Acyclicity is equivalent to $\delta=0$: a directed cycle exists exactly
when some arm is a forward path and another is a backward path. For fixed
feasible $\delta$ and $1\le s<m$ subtraction gives
\[
 I_{s+1,\delta}-I_{s,\delta}
 =L^{s-1}t^2\big((m-s-2)+(m-s-1+\delta)t\big).
\]
Also $I_{1,0}-I_{0,0}=(m-1)t^2$. Thus the acyclic maximum
occurs only at $m-1$. For $s\ge2$, $I_{s,1}$ strictly dominates
$I_{s,0}$. The last step for $\delta=1$ has opposite signs in
degrees two and $m+1$, and the preceding steps are strict increases.
For $s=m-1$ choose the exceptional arm and decide whether
its middle vertex is a source or a sink, giving $2m$ choices. The $s$ paths
have two constant direction assignments
and $2^s-2$ nonconstant ones. This also gives the count for $s=m$
by omitting the exceptional arm. So among all orientations every
other polynomial is dominated by one of $I_{m-1,1}$ and $I_{m,1}$, and these
two are incomparable. Evaluate at one for the volumes.
\end{proof}

\head{Earlier special cases}
An orientation is semi-balanced if every cycle has equally many
arcs in each direction of traversal. Here this means all $x_i$
are equal, cases covered in \cite[Example 6.5 and \S9]{KTj}.
At $s=0$ the standard polynomial is least since the first two
coefficients are fixed and the rest are nonnegative. At $m=4$
the two unrestricted maximal polynomials recover \cite[Example 3.4]{KT}.

\sect{Two maximal polynomials for the acyclic family}\label{se:both}
We return to acyclic orientations of $G_k$. The two orientations
drawn in Section~\ref{se:greatest} give all maximal polynomials.
Which ones maximize volume depends on the joining path length.

\begin{main}[Two squares]\label{th:two}
For every $k\ge1$ the only maximal polynomials among acyclic
orientations of $G_k$ are
\begin{align*}
 P_1 &= 1+3t+6t^2+5t^3+2t^4,\\
 P_k &= \frac{\br{3}^2-t^{k+1}(1+3t+3t^2+2t^3)}{1-t}
                       &&(k\ge2),\\
 Q_k &=\br{2}\br{3}\br{k+2} &&(k\ge1).
\end{align*}
On fixed labels they occur $64$ and $16$ times, respectively.
The largest normalized volume and the number attaining it are
\begin{center}\normalfont
\begin{tabular}{@{}lcccc@{}}
\toprule
Path length & $P_k(1)$ & $Q_k(1)$ & Maximizers & Number\\
\midrule
$1$ & $17$ & $18$ & $Q_1$ & $16$\\
$2$ & $24$ & $24$ & $P_2,Q_2$ & $80$\\
$k\ge3$ & $9k+6$ & $6k+12$ & $P_k$ & $64$\\
\bottomrule
\end{tabular}
\end{center}
\end{main}
\noindent
Appendix~\ref{app:table} proves the formulas and multiplicities
using \eqref{eq:arms}. The left drawing gives $P_k$ and the right
one gives $Q_k$. The two are incomparable: at degree two the coefficients
are six and five,
while at degree $k+4$ they are zero and one. To evaluate $P_k$ at one
for $k\ge2$, take the negative derivative of the displayed numerator
there. A strict coefficientwise improvement always increases the
value at one, so these two polynomials account for every volume
maximizer.

\head{A tie at length two}
At $k=2$ the two values at one are both 24, although
\[
                 P_2-Q_2=t^2+t^3-t^5-t^6.
\]
The gain in degrees two and three is offset by losses in degrees
five and six. This gives a way to make the number of maximal
polynomials arbitrarily large.

\begin{cor}\label{co:many}
In either orientation class, for every $b\ge1$ there is a connected
planar graph with exactly $b+1$ maximal polynomials, all of maximum volume.
\end{cor}
\begin{proof}
Identify one vertex from each of $b$ copies of $G_2$ in the
acyclic case, or of $K_{2,3}$ in the unrestricted case. Each cycle
lies in one copy. By \eqref{eq:support} the polynomials multiply,
and acyclicity is also tested in each copy. So the polynomials of the
new graph are the products of $b$ local polynomials.
Since all coefficients
are nonnegative, every product is
dominated by one using only the two local maximal polynomials. The $b+1$
such products, indexed by the number of copies that receive the polynomial
of larger degree,
have degrees $5b,\ldots,6b$ or $3b,\ldots,4b$,
respectively, so none dominates another.
Their volumes are all $24^b$ in the first
construction and $8^b$ in the second, because the two local maximal
polynomials agree in volume. Hence all are maximal.
\end{proof}

\sect{How far can the volume be from the bound?}\label{se:gap}
We return to acyclic signings of a simple regular matroid.
For a connected matroid $M$ of rank $d\ge2$ let $\beta(M)$
be the coefficient of $x$ in $T_M(x,0)$, equivalently the
coefficient of $t^{d-1}$ in $H_M(t)$.

\head{Relation to the classical count}
Fix a label $p$ and a sign for its column. The acyclic signings
with this choice correspond to the open regions cut out by
$y(b_e)=0$ for $e\ne p$ on the affine slice $y(a_p)=1$. The sign
pattern of a functional $y$ in the complement of these hyperplanes is
constant on each region and gives the signing. A region is bounded
precisely when $a_p$ lies in the interior
of the signed cone. Indeed a nonzero recession direction is a
functional nonnegative on all signed columns and zero on $a_p$, and such a
functional exists exactly when $a_p$ is not interior.
The number of bounded regions is $\beta(M)$ by Greene and
Zaslavsky \cite[Theorem 3.4]{GZ}. In a graph block the analogous
count prescribes the ends of an edge as the unique source and
sink \cite[Theorem 7.2]{GZ}.

For connected $M$ with palindromic $H_M$, the polygon
factorization in Corollary~\ref{co:triang} has degree $\sum_Z(|Z|-2)=d-1$ and
leading coefficient one. Thus $\beta(M)=1$. So for each signed root there
is exactly one bounded region, and Lemmas~\ref{lem:root}
and~\ref{lem:build} identify the extremal signing for each signed
root with this bounded choice. The explicit construction also
recovers every column sign in the original matrix.

This count suggests a lower bound for the deficit even when
equality fails. Acyclicity places zero at a vertex. The next
coefficient below degree $d$, the coefficient of $t^{d-1}$, detects
the columns whose rays lie
strictly inside the cone.

\begin{prop}\label{pr:gap}
For connected $M$ of rank at least two,
\[
 T_M(1,0)-\operatorname{Vol}(P_\sigma)\ \ge\
 \beta(M)-\#\{e:a_e\in\operatorname{int}C\}\ \ge\ \beta(M)-1 .
\]
\end{prop}
\begin{proof}
By \eqref{eq:ball} the coefficient of $t^{d-1}$ in $I_\sigma$
counts interior rays. Theorem~\ref{th:coeff} bounds the whole
deficit below by the deficit at that one coefficient: the difference
$H_M-I_\sigma$ has nonnegative coefficients, its coefficient of
$t^{d-1}$ is $\beta(M)-\#\{e:a_e\in\operatorname{int}C\}$, and its value at
one is the deficit.

It remains to show that at most one column is interior.
For each facet take $d-1$ independent columns in it and complete
them to a basis with another column. The dual coordinate for that
last column is an inward facet normal. By total unimodularity
and Cramer's rule it takes only the values zero and one on the
columns. Two interior columns would agree on all facet normals.
The normals span the dual space because $C$ is pointed and full
dimensional. Simplicity now rules out two such columns.
\end{proof}

\head{Examples and an open question}
The bound $\beta(M)-1$ is sharp on $K_4$, where $\beta(M)=2$
and the deficit is one. On $K_{2,m}$ the deficit can instead grow
without bound while $\beta(M)=1$. Indeed, coloring the poles first
gives the chromatic polynomial
\[
 z(z-1)^m+z(z-1)(z-2)^m=(-1)^{m+1}zT_M(1-z,0).
\]
Divide by $z$ and cancel the sign $(-1)^{m+1}$. The value at $z=0$ is
then $T_M(1,0)$, and the derivative at $z=1$ is $-\beta(M)$, the negative
of the coefficient of $x$ in $T_M(x,0)$.
For $m\ge3$ this gives $T_M(1,0)=2^m-1$ and $\beta(M)=1$.
Theorem~\ref{th:poles} gives maximum acyclic volume $3\cdot2^{m-2}$,
so the minimum deficit is $2^{m-2}-1$.

For $G_k$ deleting one joining edge leaves two square blocks and
bridges, with Tutte value nine. Contraction gives $G_{k-1}$ or,
at $k=1$, $K_{2,4}$. The deletion and contraction recurrence therefore
gives $T_M(1,0)=9k+15$, and the minimum
deficit is six at $k=1$ and nine thereafter by Theorem~\ref{th:two}.

Theorem~\ref{th:count} characterizes zero deficit. Can one
describe the minimum positive deficit structurally when $H_M$
fails to be palindromic?

\clearpage
\appendix
\sect{Calculating both polynomials for the two squares}\label{app:table}
\noindent
We prove Theorem~\ref{th:two}. Refer to the drawings in
Section~\ref{se:greatest}. Use $u$ to $w$, $w$ to $v$ and
$v$ to $u$ as reference directions, for the square at $w$, the
joining path and the square at $v$ respectively. On the joining path let
$r$ edges agree with the reference and $q=k-r$ oppose it.
By global reversal assume $r\ge q$. Write $a,b$ for the sorted
forward counts on the two arms of each square. Write $01$
for $(0,1)$, and likewise for other pairs.

\head{Local choices}
The possible pairs are $00,01,11,12,22$. The pair $02$ gives a
directed square. A cycle using both squares takes one arm of each
and the entire joining path. Thus for $q=0$ we must also exclude
pairs in which both squares have an arm of count two, because that
cycle is then directed. For $q>0$
there is no further restriction.

Give highest priority to a forward edge on the joining path.
Within each square use the rule of Section~\ref{se:paths}.
Write $\alpha(a)=2+x_2-x_1$ for $a=(x_1,x_2)$. The forbidden
side has size $\alpha(a)$, so the sum of local support weights
$t^{|J|}(1-t)^{3-|J|}$ over the supports of the square avoiding it
is $(1-t^{\alpha(a)})/(1-t)=\br{\alpha(a)}$, in agreement with
\eqref{eq:support}.

For each arm $h$ include $(x_h,s)$ once per copy of $t^s$ in
$B_h(t)$ of \eqref{eq:arms}. This gives a list $\lists_a$.
A pair $(i,s)$ contributes $t^{i+s}$ when the last complete
forward part has count $i$, and $t^{2-i+s}$ when the first
complete backward part has count $2-i$. For example, $12$ has
$B_1=1+t$ and $B_2=1$, giving $(1,0),(1,1),(2,0)$.
\begin{center}\small
\begin{tabular}{@{}cl@{\qquad}cl@{}}
\toprule
$a$ & $\lists_a$ & $a$ & $\lists_a$\\
\midrule
$00$ & $(0,0),(0,1)$ & $12$ & $(1,0),(1,1),(2,0)$\\
$01$ & $(0,0),(1,0),(1,1)$ & $22$ & $(2,0),(2,1)$\\
$11$ & $(1,0),(1,0)$ & &\\
\bottomrule
\end{tabular}
\end{center}

\head{Cycles through the joining path}
A cycle through the joining path has one arm of each square. Its
forward side consists of the $r$ forward path edges and the forward arcs
of the two arms, and its backward side of the $q$ backward path edges
and the backward arcs. The forward side is forbidden when it is at
least as large, because it contains the highest priority arc.
For complete forward parts take the largest available counts $i,j$.
A forbidden forward side occurs exactly when all $r$ forward path
edges are present and $r+i+j\ge q+4-i-j$. This test is increasing
in both counts. In the backward calculation take the largest
available backward counts $2-i,2-j$. Its test requires all $q$
backward path edges and $q+4-i-j>r+i+j$. Missing complete parts
give no exclusion in that direction.

For example, consider the two drawings with the path directed
from $w$ to $v$. Both have type $01$ on the right, since the
reference there is from $v$ to $u$. On the left square the types
are $12$ in the first drawing and $22$ in the second.

The two exclusions are disjoint. A forward witness would have
strictly larger total forward count than a backward witness.
On at least one square the former would use the higher-count arm
and the latter the lower-count arm. Together they would contain
the forbidden side of that square.

Each pair of list entries contributes to exactly one exclusion
because the forward and backward calculations have the same
multiplicities in $B_h$. Requiring $p$ path edges contributes
$t^p$ after summing freely over the others with the path rank
factor. Since $d=3+3+k-1$, we obtain
\begin{equation}\label{eq:exps}
 (1-t)I_D(t)= \br{\alpha(a)}\br{\alpha(b)}-
 \sum_{\substack{(i,s)\in\lists_a\\ (j,h)\in\lists_b}}
 t^{s+h+\max(r+i+j,\,q+4-i-j)} .
\end{equation}

\clearpage
\head{Comparing the exponents}
When both values of $\alpha$ are three, the first term on the
right of \eqref{eq:exps} is $\br{3}^2$. In all other cases use
$\br{2}\br{3}$ as a common first term, adding $2,3$ to the list
of subtracted exponents if both values are two, since
$\br{2}\br{3}-\br{2}^2=t^2+t^3$.

Within each group, raising one subtracted exponent from $i$ to
$j>i$ increases $I_D$ by $t^i+\cdots+t^{j-1}$. Compare the sorted
lists entry by entry. Each digit below is one exponent, and a
dash means a directed cycle. The two squares are interchangeable.

\begin{center}\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$a$ & $b$ & $(r,q)=(1,0)$ & $(2,0)$ & $(1,1)$\\
\midrule
$01$ & $01$ & 333444445 & 334444556 & 344445555\\
$01$ & $12$ & \textbf{333444455} & \textbf{344455566} & 334444555\\
$12$ & $12$ & --- & --- & 344445555\\
\midrule
$00$ & $00$ & 234556 & 234556 & 235667\\
$00$ & $01$ & 344455 & 344455 & 455566\\
$00$ & $11$ & 233344 & 233344 & 234455\\
$00$ & $12$ & 334445 & 344455 & 344556\\
$00$ & $22$ & 233445 & 234556 & 233445\\
$01$ & $11$ & 333344 & 334455 & 334444\\
$01$ & $22$ & \textbf{344556} & \textbf{455667} & 344556\\
$11$ & $11$ & 233333 & 234444 & 233333\\
$11$ & $12$ & 334444 & 445555 & 334444\\
$11$ & $22$ & 234455 & 235566 & 234455\\
$12$ & $22$ & --- & --- & 455566\\
$22$ & $22$ & --- & --- & 235667\\
\bottomrule
\end{tabular}
\end{center}
\noindent
At $k=1$ each bold list in the first column of exponents
dominates all others in its group in that column. At $k=2$ each bold list
in the middle
column dominates all other lists in its group in the last two
columns. The comparisons are strict against every other list.
For example, $01,22$ at $(2,0)$ gives $4,5,5,6,6,7$. In this case
\[
 (1-t)Q_2=\br{2}\br{3}-(t^4+2t^5+2t^6+t^7)
          =\br{2}\br{3}(1-t^4).
\]

For $k\ge2$ the two winning lists for $(k,0)$ increase every
entry by $k-2$ from the middle column. In the first winning pair
$i+j\ge1$, and in the second $i+j\ge2$, so the forward argument
of the maximum in \eqref{eq:exps} suffices. For a competitor,
increasing either $r$ or $q$ by one raises each exponent by at
most one. This remains true for each order statistic after sorting.
The extra entries $2,3$ stay fixed. Starting at $(2,0)$ for a
consistently directed path and $(1,1)$ for a mixed path proves all
comparisons, preserving at least one strict inequality against each
competitor. Substitution gives $P_k$ from $01,12$ and $Q_k$ from
$01,22$. Their degree-two and degree-$(k+4)$ coefficients show
incomparability.

\head{Counting orientations}
The path must be consistently directed. With its direction fixed,
either square can have type $01$. There are four ways to realize
each of $01$ and $12$, choosing the mixed arm and its forward edge.
There is just one way to realize $22$. Including the two path
directions by global reversal gives $2\cdot2\cdot4\cdot4=64$ and
$2\cdot2\cdot4\cdot1=16$, as claimed. \hfill$\square$


\clearpage
\begingroup\small
\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}
\bibitem{Abel} Z. Abel et al.
\href{https://arxiv.org/abs/0904.0262}{Every large point set contains many collinear points or an empty pentagon}.
\href{https://doi.org/10.1007/s00373-010-0957-2}{\emph{Graphs Combin.} 27 (2011), 47--60}.
Numbering follows the preprint.
\bibitem{Ad} K. Adiprasito.
\href{https://arxiv.org/abs/1812.10454}{Combinatorial Lefschetz theorems beyond positivity}.
arXiv:1812.10454. See the discussion of the combinatorial Ishida complex.
\bibitem{AS} K. Adiprasito and R. Sanyal.
\href{https://arxiv.org/abs/1405.7368}{Relative Stanley--Reisner theory and upper
bound theorems for Minkowski sums}. \emph{Publ. Math. IH\'ES} 124 (2016), 99--163.
\bibitem{BM} H. Bruggesser and P. Mani.
\href{https://doi.org/10.7146/math.scand.a-11045}{Shellable decompositions of cells and spheres}.
\emph{Math. Scand.} 29 (1971), 197--205.
\bibitem{Br} T. Brylawski.
\href{https://doi.org/10.2307/1997928}{The broken-circuit complex}.
\emph{Trans. Amer. Math. Soc.} 234 (1977), 417--433.
\bibitem{EL} C. Eur and T. Lam.
\href{https://arxiv.org/abs/2502.20782}{Canonical forms of oriented matroids}.
\href{https://doi.org/10.1112/blms.70272}{\emph{Bull. Lond. Math. Soc.} 58 (2026), e70272}.
\bibitem{GRV} I. Gitler, E. Reyes and R. H. Villarreal.
\href{https://arxiv.org/abs/math/0603718}{Ring graphs and complete intersection toric ideals}.
\href{https://doi.org/10.1016/j.disc.2009.03.020}{\emph{Discrete Math.} 310 (2010), 430--441}.
Numbering follows the preprint.
\bibitem{GZ} C. Greene and T. Zaslavsky.
\href{https://scholarship.haverford.edu/mathematics_facpubs/126/}{On the interpretation of Whitney numbers through arrangements of hyperplanes, zonotopes, non-Radon partitions, and orientations of graphs}.
\emph{Trans. Amer. Math. Soc.} 280 (1983), 97--126.
\bibitem{KTj} T. K\'alm\'an and L. T\'othm\'er\'esz.
\href{https://arxiv.org/abs/2105.00960}{Root polytopes and Jaeger-type dissections for directed graphs}.
\emph{Mathematika} 68 (2022), 1176--1220.
\bibitem{KT} T. K\'alm\'an and L. T\'othm\'er\'esz.
\href{https://doi.org/10.1137/23M1615437}{Degrees of interior polynomials and parking function
enumerators}. \emph{SIAM J. Discrete Math.} 39 (2025), 631--656.
\href{https://arxiv.org/abs/2304.03221}{Author version}.
\bibitem{KTm} T. K\'alm\'an and L. T\'othm\'er\'esz.
\href{https://arxiv.org/abs/2409.18902}{Graph minors, Ehrhart theory, and a monotonicity property}.
arXiv:2409.18902.
\bibitem{Le} D. V. Le.
\href{https://arxiv.org/abs/1305.5795}{On the Gorensteinness of broken circuit complexes and Orlik--Terao ideals}.
\href{https://doi.org/10.1016/j.jcta.2013.12.007}{\emph{J. Combin. Theory Ser. A} 123 (2014), 169--185}.
Numbering follows the preprint.
\bibitem{Lee} C. W. Lee.
\href{https://doi.org/10.1007/BF02711516}{P.L.-spheres, convex polytopes, and stress}.
\emph{Discrete Comput. Geom.} 15 (1996), 389--421.
\bibitem{LM} G. Liu and A. Mason.
\href{https://doi.org/10.5802/alco.409}{$h$-vector inequalities under weak maps}.
\emph{Algebr. Comb.} 8 (2025), 479--493.
\bibitem{OS} P. Orlik and L. Solomon.
Combinatorics and topology of complements of hyperplanes.
\emph{Invent. Math.} 56 (1980), 167--189.
\bibitem{SAF} S. Farhat. \emph{Ordered spins on gain graphs. Reconstruction,
positivity and chromatic roots}. Companion manuscript,
\S\S7.1--7.2. A published preprint edition is available at \href{https://doi.org/10.5281/zenodo.25466245}{doi:10.5281/zenodo.25466245}.
\bibitem{St} R. P. Stanley.
\href{https://math.mit.edu/~rstan/pubs/pubfiles/40.pdf}{Decompositions of rational convex polytopes}.
\emph{Ann. Discrete Math.} 6 (1980), 333--342.
\bibitem{TW} T.-S. Tay and W. Whiteley.
\href{https://doi.org/10.1006/aama.2000.0695}{A homological interpretation of skeletal rigidity}.
\emph{Adv. Appl. Math.} 25 (2000), 102--151.
\end{thebibliography}
\endgroup
\end{document}